\documentclass[11pt,a4paper,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=232mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the eighty-eighth paper in the series \emph{Complex Geometry of Integers}.}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\spn}{span}

\newcommand{\F}{\mathbb F}
\newcommand{\HH}{\mathcal H}
\newcommand{\W}{\mathcal W}
\newcommand{\calC}{\mathcal C}
\newcommand{\ac}[2]{\{#1,#2\}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\hex}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon \nolinkurl{#1}}}
\title[CGI 88 --- Sharp thresholds for Gramian eigenvalues]{CGI 88 --- When Do Two Coupled Inputs Improve\\ Controllability? Sharp Thresholds for\\ Gramian Eigenvalues}
\hypersetup{pdftitle={CGI 88 — When Do Two Coupled Inputs Improve Controllability? Sharp Thresholds for Gramian Eigenvalues}}
\subjclass[2020]{Primary 93B05, 15A18. Secondary 47A63, 62K05, 15B05}
\keywords{Controllability Gramian, Lyapunov equation, Cauchy matrix, optimal design, operator monotone function, determinantal probability}
\begin{document}
\begin{abstract}
We maximize an eigenvalue of the infinite-horizon controllability
Gramian over self-adjoint decay operators bounded below by the
identity and input matrices of operator norm at most one.
For two inputs the optimum at index \(2n\) equals the
one-input optimum at index \(n\). At \(2n-1\) it exceeds that
benchmark exactly for \(n\ge4\).
We also determine the exact number of eigenvalues above the
one-input threshold for any number of inputs through order seven.
For a class of weighted Gramians, a strict advantage over every
split of the inputs forces every optimizer to use precisely
\(k\) active states at index \(k\). The least decay rate and the
last active Gramian eigenvalue have the same multiplicity.
For two or more inputs this multiplicity is at least two.
For every positive operator monotone weight the first
three scalar thresholds hold at every rank. We determine
the scalar blocks forced by equality, also for several ranges
of matrix square-root differences with signed updates.
The proof uses a matrix factorization, a second variation and a
determinantal probability on subsets of the spectrum.
\end{abstract}
\maketitle

\section{The first gain from two inputs}\label{sec:intro}

For a system \(\dot z=-Xz+Uu\) with \(X=X^*\ge I\), write
\[
 M=\int_0^\infty \ee^{-tX}UU^*\ee^{-tX}\dd t .
\]
Let \(L_r(k)\) be the largest possible \(k\)th eigenvalue of \(M\)
when \(U\) has \(r\) columns and \(\norm U\le1\).
We use decreasing order, count multiplicities and append zeros.
The dimension and the decay rates are free. All norms of operators
are operator norms. We work over \(\F=\R\) or \(\C\), with each
optimization carried out over the specified field.

For each of the first six indices, two independent copies of a
suitable single-input design attain the optimum. Coupling first
gives a strict gain at index seven. Examples~\ref{ex:seven}
and~\ref{ex:heat} exhibit this gain in a seven-state system
and on seven heat modes of a square torus. A separate construction
starting from three rates explains how the gain persists at
higher orders.

\begin{thm}[Gramian thresholds]\label{thm:main}
For every \(n\ge1\),
\[
 \begin{aligned}
 L_2(2n)&=L_1(n),\\
 L_2(2n-1)&=L_1(n) && (n\le3),\\
 L_2(2n-1)&>L_1(n) && (n\ge4).
 \end{aligned}
\]
For \(r\ge1\), let \(a_n(r)\) be the largest number of eigenvalues
of \(M\) strictly greater than \(L_1(n)\) under the same budget.
Then
\begin{equation}\label{eq:counts}
 a_n(r)=
 \begin{cases}
 (n-1)r,&1\le n\le3,\\
 (n-1)r+\floor{r/2},&4\le n\le7.
 \end{cases}
\end{equation}
For \(n\ge8\),
\((n-1)r+\floor{r/2}\le a_n(r)\le nr-1\).
The conclusions hold also when \(X\) may be unbounded
on a Hilbert space.
\end{thm}

For instance, at \(n=4\) and \(r=5\) the last index admitting
an improvement is \(17\). At indices \(18,19,20\) the best value
equals \(L_1(4)\). For general \(n\) the equality at \(rn\)
follows from the trace comparison in \cite{trace}. The strict
two-input construction for all \(n\ge4\) and the upper bounds
before the last index in \eqref{eq:counts} require separate arguments.

\subsection*{The structure of an optimizer}
Let \(f\) be strictly positive and operator monotone on \((0,\infty)\).
The weighted problem has cost
\begin{equation}\label{eq:cost}
 d_f(r,k)=\inf\{\norm U^2:\lambda_k(K_f)\ge1\},
 \qquad K_f=f(X)^{-1/2} M f(X)^{-1/2}.
\end{equation}
Here \(X\ge I\), \(U:\F^r\to\HH\), and the state space \(\HH\)
is arbitrary. Set \(d_f(r,0)=0\). For \(f=1\),
\(d_1(r,k)=1/L_r(k)\). For \(f(x)=x/2\) this formulation gives
the minimum norm cost of a square-root difference
(Section~\ref{sec:root}).

Write \(d=d_f(r,k)\). The condition
\begin{equation}\label{eq:gap}
 d<\max\{d_f(s,j),d_f(r-s,k-j)\}
 \quad(1\le s<r,\quad 0\le j\le k)
\end{equation}
means that splitting the inputs between two independent systems
always costs more. Including \(j=0,k\) tests unused input directions.
Let the active space be the closed span of \(E_X(B)Uu\) over
Borel sets \(B\) and vectors \(u\), where \(E_X\) is the spectral
measure of \(X\). It reduces \(X\) and contains the range of \(U\).

\begin{thm}[Rigidity]\label{thm:rigid}
The infimum in \eqref{eq:cost} is attained in dimension \(k\).
Assume \eqref{eq:gap} and \(k>0\). Every optimizer has
\(U^*U=dI_r\) and active dimension exactly \(k\).
Moreover \(d_f(r,k+1)>d\).
On the active space put \(Q=M-f(X)\). Then \(Q\ge0\) and
\begin{equation}\label{eq:contact}
 \dim\ker(X-I)=\dim\ker Q=\dim\ker(K_f-I)=h,
 \qquad 1\le h\le r .
\end{equation}
The space \(\ker Q\) is cyclic for \(X\), and
\(\ker(X-I)\) is cyclic for \(Q\). If \(r\ge2\),
then \(k>3r\) and \(h\ge2\).
\end{thm}

A subspace is cyclic for a matrix if its images under all powers
of the matrix span the space. In Theorem~\ref{thm:main} with
\(r=2,\ k=2n-1,\ n\ge4\), the two multiplicities in
\eqref{eq:contact} are exactly two. In particular every optimal
unweighted Gramian on the active space has a double last eigenvalue.
Each eigenspace of \(X\) has dimension at most two.

\begin{thm}[Three universal thresholds]\label{thm:univ}
For every positive operator monotone \(f\), every \(r\ge1\)
and \(1\le k\le3r\),
\[
 d_f(r,k)=d_f(1,n),\qquad n=\ceil{k/r}.
\]
Write \(k=(n-1)r+p\). The scalar optimal measure of order \(n\)
is unique. In a suitable orthonormal input basis every minimizing
measure contains at least \(p\) copies of this scalar measure
as direct summands.
\end{thm}

Here the matrix measure of a system is \(U^*E_X(\cdot)U\).
Section~\ref{sec:reduce} proves the equivalent formulation
for general matrix measures. The fourth scalar threshold can
already fail for \(f=1\), by Theorem~\ref{thm:main}.
For the proof we obtain a rational matrix \(\Phi(y)\) with
\(\Phi(y)^*\Phi(y)\le f(y)I_h\). Equality in some direction
occurs precisely at the active rates, with the same multiplicities
(Theorem~\ref{thm:matrix}).

\subsection*{Relation to earlier work}
Chen and Belabbas \cite[Theorem~1]{cb} optimize a single actuator
for a given symmetric matrix with simple positive spectrum.
Their Cauchy inverse also gives the scalar calculation at fixed
nodes below. Zhu and Roy \cite{zr} bound Gramian eigenvalue ratios
in terms of partial condition numbers of a symmetric system.
Tr\'elat and Zuazua \cite{tz} study the smallest Gramian
eigenvalue for a fixed system and a trace constraint on the input
covariance. For a fixed system matrix, \cite[Theorem~1.1]{short}
determines the leading short-time asymptotics of an optimized
Gramian eigenvalue under a trace budget. At infinite horizon,
\cite[Corollary~7.1]{trace} gives a multiplicity criterion for
attaining a trace-budget bound on a prescribed spectrum.
Here we optimize the spectrum of \(X\) as well as \(U\), subject
to a lower bound on the rates and an operator norm budget.

For weighted Cauchy designs the trace budget leads to commuting
optimal weights and a balanced scalar allocation \cite[Theorem~2.1]{trace}.
Under \eqref{eq:gap} the weights cannot admit a common nontrivial
reducing subspace. We obtain a unique normalized multiplier,
and we use it to compare second variations in the decay
coordinates and in the spectrum of the multiplier.
A prefix inequality for this second spectrum uses
the marginal kernel of a determinantal probability
\cite[Theorem~2.2]{kt}.

The two-input comparison for \(f(x)=x/2\) changes at
\(n=7\) \cite[Theorem~1.2]{transition}. The contact and inertia
arguments in \cite{transition,elliptic} suggest the two simultaneous
spectral tests used here. The unweighted problem has a different
contact formula. It gives the three-rate example, a construction
valid for all large orders and four small simultaneous projections.
The proof includes the transfer argument for this kernel.
For square roots, \cite[Proposition~8.1]{transition} gives
\(p\) reducing scalar blocks through order six, including signed
updates. The terminal equality at \(k=rn\) was classified for all
orders in \cite[Theorem~1.2]{trace}. Theorem~\ref{thm:signed}
extends the count at interior indices to orders seven through
seventeen, using the projection certificates in \cite{elliptic}.
The bound is sharp at order seventeen.

\section{Compression and the operator norm budget}\label{sec:reduce}

Write \(\ac AB=AB+BA\) and
\(\calC_A(B)=\int_0^\infty \ee^{-tA}B\ee^{-tA}\dd t\)
for a strictly positive matrix \(A\).
This positive linear map inverts \(H\mapsto\ac AH\) and is
self-adjoint for the trace pairing. In particular \(M=\calC_X(UU^*)\).
The function \(g(x)=xf(x)\) is operator convex. Indeed the
positive integral representation \cite[Theorem~4.9]{hansen}
writes \(f\) as a finite positive mixture of
\[
 f_\theta(x)=\frac{x}{\theta+(1-\theta)x},\qquad 0\le\theta\le1 .
\]
The endpoints give \(1,x\). Interior terms are positive multiples
of \(x/(x+a)\), \(a>0\), and
\(x^2/(x+a)=x-a+a^2/(x+a)\).
In particular \(g\) is strictly convex as a scalar function
unless \(f\) is constant.

\begin{lem}[Compression]\label{lem:compression}
For \(k>0\), the cost in \eqref{eq:cost} equals the least
\(\norm U^2\) on \(k\)-dimensional spaces subject to
\begin{equation}\label{eq:finite}
 X\ge I,\qquad M=\calC_X(UU^*),\qquad Q=M-f(X)\ge0 .
\end{equation}
\end{lem}
\begin{proof}
We give the domain details for a self-adjoint \(X\ge I\).
The Gramian is positive trace class, with
\(\tr M\le\tr(U^*U)/2\). Its range lies in \(\operatorname{dom}X\).
In a spectral representation on the active space its kernel is
\(\sum_j b_j(x)b_j(y)^*/(x+y)\), where the \(b_j\) represent the
columns of \(U\). Multiplication by \(x\) still gives a
Hilbert--Schmidt kernel since \(x/(x+y)\le1\). This proves the
range assertion by spectral truncation and gives
\(\ac XM=UU^*\) on \(\operatorname{dom}X\).
The inactive space contributes zero.

The form of \(Q=M-f(X)\) is nonnegative on a \(k\)-dimensional
subspace if \(\lambda_k(K_f)\ge1\). Apply \(f(X)^{-1/2}\)
to the first \(k\) eigenvectors of \(K_f\).
The spectral space of \(Q\) in \([0,\infty)\) is finite dimensional
since \(M\) is compact and \(f(X)\ge f(1)I>0\).
It has dimension at least \(k\). Each eigenvector \(w\) in it,
of eigenvalue \(\lambda\ge0\), belongs to \(\operatorname{dom}X\)
by \(w=(f(X)+\lambda I)^{-1}Mw\).

Choose \(k\) such orthonormal eigenvectors and use subscript
\(0\) for compression to their span, or projection of the input.
Since the span reduces \(Q\),
\[
 \ac{X_0}{Q_0}=U_0U_0^*-2g(X)_0 .
\]
Here \(g(X)_0\) is a form compression. It is finite since \(g\)
grows at most quadratically. The compression inequality
\(\Delta=g(X)_0-g(X_0)\ge0\) follows term by term from
the representation above. For \(x^2\) it is the squared norm of
the omitted component. For \((x+a)^{-1}\) it follows by restricting
the maximum of
\(2\operatorname{Re}\ip wv-\ip{(X+aI)v}v\)
to the chosen span. It follows that
\begin{equation}\label{eq:upgrade}
 \calC_{X_0}(U_0U_0^*)-f(X_0)=Q_0+2\calC_{X_0}(\Delta)\ge0 .
\end{equation}
Conversely \eqref{eq:finite} gives \(K_f\ge I\).
In an eigenbasis of \(X\) the diagonal inequalities in
\eqref{eq:finite} give
\(2x_i f(x_i)\le \norm{u_i}^2\le\norm U^2\),
where \(u_i^*\) is row \(i\) of \(U\).
Thus bounded sublevels are compact in the finite formulation.
Distinct rates with sufficiently large scalar weights give
feasibility by the Cauchy determinant.
\end{proof}

\subsection*{Matrix measures}
A positive semidefinite \(r\)-by-\(r\) matrix measure \(\Sigma\) on \([1,\infty)\)
of finite mass gives the operator
\[
 T_\Sigma=\int w_xw_x^*\otimes\dd\Sigma(x),\qquad
 w_x(t)=\ee^{-xt}/\sqrt{f(x)},\qquad
 \ip{w_x}{w_y}=\frac{1}{(x+y)\sqrt{f(x)f(y)}} .
\]
The cost is \(\norm{\Sigma([1,\infty))}\). For
\(\Sigma(B)=U^*E_X(B)U\), the map
\(\xi\mapsto[t\mapsto U^*\ee^{-tX}f(X)^{-1/2}\xi]\)
has Gram products \(K_f\) and \(T_\Sigma\).
Conversely take the completion of vector-valued simple functions
for the seminorm \(\int v(x)^*\dd\Sigma(x)v(x)\), after factoring
out the null space. Use multiplication by \(x\) for \(X\) and
the constant functions for the columns of \(U\).
This representation is active. For atomic measures its dimension
is the sum of the ranks of the masses. A finite-dimensional
representation has finite spectral support.

\begin{lem}[Last index]\label{lem:last}
Let \(b_j=d_f(1,j)\). Then \(b_{j+1}>b_j\) for \(j\ge0\) and
\begin{equation}\label{eq:terminal}
 d_f(r,rn)=b_n,\qquad d_f(r,k)\le b_{\ceil{k/r}} .
\end{equation}
In particular, if \(r\ge2\) and \(d_f(r,rn-1)<b_n\), then
\eqref{eq:gap} holds at that index.
\end{lem}
\begin{proof}
A scalar optimizer of dimension \(j+1\) has no zero row in an
eigenbasis of \(X\), by \eqref{eq:finite}. Deleting one rate
retains feasibility and strictly decreases the cost.
The upper bounds follow by direct sums. At \(rn\) use a finite
optimizer and restrict to its finite rate set. The balanced
trace theorem \cite[Theorem~2.1]{trace}, applied with
\(c(x)=1/\sqrt{f(x)}\), gives
\(\tr U^*U\ge r b_n\). The scalar minimum on the restricted set
is at least \(b_n\). The set has at least \(n\) rates since each
weight has rank at most \(r\). This proves the reverse bound.
In a split of \(rn-1\) one of the two parts has at least \(n\)
times its number of inputs. Its cost is at least \(b_n\).
\end{proof}

In the scalar case, distinct rates on a \(j\)-dimensional feasible
block are necessary. Indeed the rows of \(U\) within any rate
must be independent, by compressing \(M\ge f(X)\) to that
eigenspace. Thus the scalar minimum is the same in both fields.
For a design with commuting weights one can diagonalize them
simultaneously and split the counts across independent inputs.
The least possible cost of such a design at \(k\) is
\(b_{\ceil{k/r}}\).

\section{The multipliers and the two kernels}\label{sec:mult}

Here and in Sections~\ref{sec:index} and~\ref{sec:matrix} assume \eqref{eq:gap} and
\(k>0\). Fix a minimizing \(k\)-dimensional block in
\eqref{eq:finite}. Then \(U\) has full column rank. Otherwise
one can discard an input, contrary to \eqref{eq:gap}.
The matrices \(X,UU^*\) have no nontrivial common reducing
subspace. Such a decomposition would reduce \(M\) and \(f(X)\).
Both parts would have positive input rank by \eqref{eq:finite},
and their ranks would add to \(r\), giving a forbidden split.

\begin{prop}\label{prop:mult}
There is a unique normalized system of Hermitian matrices
\(Y,E,D\ge0\), \(N=\calC_X(Y)\), satisfying
\begin{align}
 NU&=UD,& \tr D&=1,& D(dI-U^*U)&=0,\label{eq:kkt1}\\
 YQ&=0,& E(X-I)&=0,& E&=\ac QN+2\,\mathrm D g_X[N].
 \label{eq:kkt2}
\end{align}
Here \(\mathrm D\) is the Fr\'echet derivative.
Both \(N,D\) are positive definite. Moreover
\[
 \ran Y=\ker Q,\qquad \ran E=\ker(X-I),
 \qquad \rank Y=\rank E.
\]
\end{prop}
\begin{proof}
Use the constraints \(dI-U^*U,\ Q,\ X-I\ge0\) with \(M\)
eliminated by its Lyapunov equation.
The derivatives in the direction
\(\dot X=X,\ \dot U=2U,\ \dot d>4d\) are all positive definite.
Indeed \(\dot M=3M\) and \(xf'(x)\le f(x)\) by the integral
representation. First-order separation thus gives positive
semidefinite multipliers with cost multiplier one.
More explicitly, separate the linear space of cost and constraint
variations from the open cone with negative cost variation
and positive definite variations on the three constraint kernels.
An intersection would give an improvement by a small step,
using Schur complements on the kernels. The strict direction
excludes a zero cost multiplier. Extend the resulting multipliers
by zero off the kernels.

The Lagrangian, with the equation for \(M\) restored, is
\[
 d+\tr D(U^*U-dI)-\tr YQ-\tr E(X-I)
        +\tr N(\ac XM-UU^*).
\]
Stationarity in \(M\) gives \(\ac XN=Y\).
Stationarity in \(X\) gives
\(E=\ac MN+\mathrm D f_X[Y]\).
The derivative is self-adjoint for the trace pairing by the
divided-difference formula, also immediate from the integral
representation. In an eigenbasis of \(X\), the identity
\[
 f(x)+f(y)+(x+y)f^{[1]}(x,y)=2g^{[1]}(x,y)
\]
gives \eqref{eq:kkt2}, with diagonal values given by continuity.
Variation of \(U,d\) gives \eqref{eq:kkt1}.

Positivity of \(\calC_X\) gives \(N\ge0\).
For \(w\in\ker N\) we have \(w^*Yw=0\), hence \(Yw=0\) and
\(NXw=0\). Also \(N\) commutes with \(UU^*\) by \eqref{eq:kkt1}.
Thus \(\ker N\) reduces both matrices above. Since \(UD\ne0\),
we get \(N>0\). Full column rank now implies \(D>0\), and hence
\(U^*U=dI_r\).

Set \(h=\rank Y\). On each \(x\)-eigenspace of \(X\), the
compression of \(Y\) is \(2x\) times that of \(N\). Thus
every such eigenspace has dimension at most \(h\).
For the three basic functions \(f=1,x,x/(x+a)\), respectively,
\(\mathrm D g_X[N]\) is
\[
 N,\qquad Y,\qquad
 (X+aI)^{-1}(XNX+aY)(X+aI)^{-1}.
\]
It is therefore positive definite unless \(f(x)=b x\), \(b>0\).
If it is positive definite, compression of \eqref{eq:kkt2}
to \(\ker Q\) gives
\[
 h\le\dim\ker Q\le\rank E\le\dim\ker(X-I)\le h .
\]

For \(f(x)=b x\), compression first gives
\(h\le\rank E\le\dim\ker(X-I)\le h\).
Take \(w\in\ker Q\cap\ker Y\). Then \(w^*Ew=0\), so \(Ew=0\),
\(Nw\in\ker Q\) and \(XNw=-NXw\). The maps \(M,bX\) agree on \(\ker Q\).
Consequently
\[
 0\le w^*UU^*Nw
   =2b\ip{Xw}{XNw}=-2b\ip{Xw}{NXw}.
\]
The initial inequality uses commutation. This forces \(w=0\),
so \(\dim\ker Q=h\) here too. The two range identities follow.
Finally \(U^*\) is injective on \(\ker Q\) since there
\(\norm{U^*w}^2=2\ip w{g(X)w}\), giving \(h\le r\).

For uniqueness, two distinct solutions define an affine line
satisfying all the linear equalities. Along the line impose
positivity on \(D\), \(Y|_{\ker Q}\) and \(E|_{\ker(X-I)}\).
All three are positive definite at a solution. Some finite
endpoint of the feasible interval must make one singular,
since a nonconstant Hermitian affine function cannot be
positive semidefinite on the whole real line.
At that endpoint the preceding argument forces the same three
matrices to be positive definite. This proves uniqueness.
\end{proof}

The space \(\ker Q\) is cyclic for \(X\) because \(Y\) is positive
definite after compression to each eigenspace. On every positive
eigenspace of \(Q\), \eqref{eq:kkt2} gives strictly positive
compression of \(E\). On \(\ker Q\) this follows from the same
equation and the range identities. Thus \(\ker(X-I)\) is cyclic
for \(Q\). The kernels of \(Q\) and \(K_f-I\) have equal dimension
by congruence.

\begin{cor}\label{cor:active}
Every minimizing system has active dimension \(k\).
Every minimizing measure is atomic with
\(\sum_x\rank\Sigma(\{x\})=k\), and its total mass is \(dI_r\).
Furthermore \(d_f(r,k+1)>d\).
\end{cor}
\begin{proof}
Apply Lemma~\ref{lem:compression} to any optimizer.
The compressed block minimizes, so \(U_0^*U_0=dI\).
Since \(U^*U\le dI\), all input columns lie in the chosen span.
Use its multipliers in \eqref{eq:upgrade}. Complementarity gives
\[
 0=\tr YQ_0+2\tr N\Delta .
\]
Both terms are nonnegative. As \(N>0\), \(\Delta=0\).
If \(f\) is nonconstant, equality in scalar Jensen on each
eigenvector of \(X_0\) forces it to be an eigenvector of \(X\),
by strict convexity of \(g\). The span therefore reduces \(X\).

For constant \(f\) the span reduces \(M\).
A positive eigenvalue on the complement would have an eigenvector
\(w\in\operatorname{dom}X\) with
\(0=\norm{U^*w}^2=2\lambda\ip w{Xw}>0\).
Thus \(M\) vanishes on the complement. The off-diagonal
part of the Lyapunov equation on the span, where \(M_0>0\),
shows that \(X\) leaves it invariant.

The active dimension is at least \(k\) because \(K_f\) has at
least \(k\) positive eigenvalues. This proves equality and the
measure assertion. A minimizing system at \(k+1\) of cost \(d\)
would contradict the dimension conclusion at \(k\).
\end{proof}

\section{Exclusion of a simple critical eigenvalue}\label{sec:index}

We prove that \(h\ge2\) when \(k\ge2r,\ r\ge2\).
Section~\ref{sec:univ} will exclude smaller \(k\) under the gap.
Suppose \(h=1\) and write \(Y=vv^*, E=zz^*\).
Every eigenvalue of \(N\) is simple, since on its eigenspace
the compression of \(vv^*=\ac XN\) is positive definite.
In its eigenbasis, after phase changes,
\begin{equation}\label{eq:dualform}
 N=\diag(\nu_1,\ldots,\nu_k),\quad
 0<\nu_1<\cdots<\nu_k,\quad v_i>0,\qquad
 X_{ij}=\frac{v_i v_j}{\nu_i+\nu_j}.
\end{equation}
By \eqref{eq:kkt1} the projection \(\Pi=UU^*/d\) is diagonal.
Let \(S_0\) be the set of its \(r\) unit entries.
All of \(X,\Pi,Q,E\) are now real, and \(z\) can be chosen real.
For a complex optimum these matrices still minimize among real
variations, since every real rank-\(r\) projection supplies a
permitted input. We use real variations throughout this section.

\subsection{An index bound}
With \(d\) fixed, vary the positive definite \(X\), the orthogonal
projection \(\Pi\) of rank \(r\), and the two real vectors \(v,z\).
Consider the function
\begin{equation}\label{eq:action}
 \begin{split}
 \mathcal L
 &=-v^{\mathsf T}Qv-z^{\mathsf T}(X-I)z,\qquad
 Q=d\calC_X(\Pi)-f(X),\\
 &=2\tr N g(X)-d\tr N\Pi-z^{\mathsf T}(X-I)z,
 \qquad N=\calC_X(vv^{\mathsf T}).
 \end{split}
\end{equation}
The second expression uses \(\ac XN=vv^{\mathsf T}\).
The point is stationary by Proposition~\ref{prop:mult}.
In particular, variations of \(\Pi\) pair to zero with \(N\)
because the two commute.

\begin{lem}\label{lem:inversions}
The number of pairs \(i\in S_0,\ j\notin S_0,\ j>i\) is at most \(k-1\).
\end{lem}
\begin{proof}
First bound the negative index of the Hessian of \(\mathcal L\)
by \(2k-1\). Impose
\[
 v^{\mathsf T}\dot Qv=z^{\mathsf T}\dot X z=0 .
\]
This costs just one real linear equation, since the two quantities
sum to zero by stationarity and \(\dot X=I\) makes the second
positive. With the dagger denoting the inverse on the range,
impose \(2k-2\) more equations by fixing the orthogonal components
\[
 \dot v_\perp=-Q^\dagger\dot Qv,\qquad
 \dot z_\perp=-(X-I)^\dagger\dot Xz .
\]
The quadratic coefficient of \(\mathcal L\) on these variations
is the negative of the sum of the two scalar Schur coefficients
on the kernels, tested on \(v,z\) with their given lengths.
Indeed for \(Q+t\dot Q+t^2Q_2+o(t^2)\) this Schur coefficient is
\(v^{\mathsf T}(Q_2-\dot Q Q^\dagger\dot Q)v\).
The formula for \(X-I\) is identical with \(z\) in place of \(v\).
The parallel components of the vector derivatives do not enter.

If the sum were positive, add \(c t^2 I\) to the path of \(X\).
The coefficients change by
\((-c\norm z^2,c\norm z^2)\), again by first-order stationarity.
Some \(c\) makes both positive. Then \(Q\) and \(X-I\) are
positive definite for small nonzero \(t\), and reducing \(d\)
slightly is possible. This contradicts minimality.
We have a nonnegative subspace of codimension \(2k-1\).

For the reverse count change coordinates from \((X,v)\)
to \((N,v)\). The smooth local inverse is
\(X=\calC_N(vv^{\mathsf T})\). At a critical point the inertia
of the Hessian is unchanged. Hold \(N\) fixed in the second
expression in \eqref{eq:action}. Rotating a selected axis \(i\)
towards an unselected axis \(j>i\) gives the negative quadratic
coefficient \(-d(\nu_j-\nu_i)\). These contributions add for
arbitrary linear combinations, as follows by expanding the
orthogonal conjugation of \(\Pi\) by an exponential of a
skew-symmetric off-diagonal matrix.

The remaining variables give at least \(k\) further negative
directions. Taking \(\dot z\perp z\) gives \(k-1\). With
\(\dot v=v,\ \dot z=c z\) we have \(\dot X=2X\) in these
coordinates. The coefficient contains \(-4c\norm z^2\) and a
term independent of \(c\), and has zero mixed terms with the
previous \(k-1\) directions since \(Xz=z\). Take \(c\) large.
The projection term is separate. Subtracting \(k\) from the
upper bound \(2k-1\) proves the claim.
\end{proof}

\subsection{Scaling an initial segment}
Fix \(1\le m<k\). Use subscript \(m\) for the first \(m\)
rows and columns, or the first \(m\) coordinates of a vector.
For \(0<t\le1\), replace \(\nu_i,v_i\) by \(t\nu_i,\sqrt t\,v_i\)
for \(i\le m\), and form \(X(t)\) by \eqref{eq:dualform}.
Unadorned quantities refer to \(t=1\).

\begin{lem}\label{lem:prefix}
For \(G(t)=2\tr N(t)g(X(t))\),
\[
 z^{\mathsf T} X'(1)z<0,\qquad
 G'(1)\ge2\tr N_m g(X_m).
\]
\end{lem}
\begin{proof}
Write \(X=\diag(\sqrt{a_i})\,C\,\diag(\sqrt{a_i})\) with
\(a_i=v_i^2/(2\nu_i)\) and \(C_{ij}=2\sqrt{\nu_i\nu_j}/(\nu_i+\nu_j)\).
The \(a_i\) stay fixed. Conjugating \(C^{-1}\) by alternating
signs gives the positive matrix with entries
\[
 C_{ij}\ell_i\ell_j,\qquad
 \ell_i=\prod_{j\ne i}\frac{\nu_i+\nu_j}{|\nu_i-\nu_j|},
\]
by the Cauchy inverse. Under the scaling every \(\ell_i\)
has positive derivative at \(1\). Each \(C_{ij}\) has nonnegative
derivative. The top eigenvalue of the sign-conjugated \(X^{-1}\)
has strictly positive derivative, by its strictly positive
eigenvector. At \(t=1\) it is the reciprocal of the simple
eigenvalue of \(X\) on \(z\). This gives the first assertion.

For the second assertion it suffices to treat the three kinds
of functions in the integral representation. Differentiation
under the finite measure is valid by uniform smoothness on a
compact positive spectral interval, using \(f_\theta\).
For \(f=1\), \(G(t)=\norm{v(t)}^2\), and we have equality.
For \(f(x)=x\) use
\[
 2\tr N X^2=\sum_{i,j}\frac{v_i^2 v_j^2}{\nu_i+\nu_j}.
\]
The internal sum on the first \(m\) indices scales linearly.
Every cross term has positive derivative.

Let \(f(x)=x/(x+a)\), \(a>0\), so that
\(g(x)=x-a x/(x+a)\). Put \(K=X(X+aI)^{-1}\).
We need
\begin{equation}\label{eq:dpp}
 \left.\frac{\dd}{\dd t}\tr N(t)K(t)\right|_{t=1}
     \le \tr N_m X_m(X_m+aI)^{-1}.
\end{equation}
On subsets \(J\subseteq\{1,\ldots,k\}\) assign probabilities
proportional to \(\det(X[J]/a)\), where \(X[J]\) is the
principal submatrix and the empty determinant is one.
For any \(B\), the probability of \(B\subseteq J\) is
\(\det K[B]\). Indeed the generating polynomial
\(\det(I+\diag(1+s_i)X/a)/\det(I+X/a)\)
equals \(\det(I+\diag(s_i)K)\). Compare coefficients
of \(\prod_{i\in B}s_i\).

Thus \(\tr NK\) is the expectation of
\(H(J)=\sum_{i\in J}\nu_i\). The Cauchy determinant gives
\[
 \det(X[J]/a)
   =\prod_{i\in J}\frac{a_i}{a}
      \prod_{\substack{i<j\\ i,j\in J}}
       \left(\frac{\nu_i-\nu_j}{\nu_i+\nu_j}\right)^2 .
\]
The log derivative of this weight at \(1\) is a sum of
negative multiples of \(\mathbf1_{\{i,j\}\subseteq J}\)
for \(i\le m<j\). Each such indicator has nonnegative covariance
with \(H\). To see this, tilt the probabilities by \(\exp(sH)\).
The matrix changes to \(\ee^{sN/2}X\ee^{sN/2}\).
Its marginal kernel has derivative at \(s=0\)
\[
 \frac a2 (X+aI)^{-1}vv^{\mathsf T}(X+aI)^{-1}\ge0 .
\]
Every principal determinant of the marginal kernel has
nonnegative derivative. This derivative is the covariance
of the inclusion indicator with \(H\).

In differentiating the expectation the probability variation
therefore contributes at most zero. The change in \(H\) itself
contributes \(\tr N_m K_m\). Compression of the inverse gives
\(K_m\le X_m(X_m+aI)^{-1}\), proving \eqref{eq:dpp}.
\end{proof}

\begin{proof}[Exclusion when \(k\ge2r,\ r\ge2\)]
Use the scaling in \eqref{eq:action}, holding \(z,\Pi\) fixed.
Stationarity and Lemma~\ref{lem:prefix} give
\begin{equation}\label{eq:prefix}
 d\sum_{\substack{i\in S_0\\i\le m}}\nu_i
  =G'(1)-z^{\mathsf T}X'(1)z
  >2\tr N_m g(X_m)\ge\nu_1 b_m .
\end{equation}
For the last inequality use \(X_m\ge I\) as a decay matrix.
Set \(B=f(X_m)^{1/2}\). The Gramian
\(B N_m B/\nu_1\ge f(X_m)\) comes from the single column
\(Bv_m/\sqrt{\nu_1}\) by \eqref{eq:dualform}, and its cost is
\(2\tr N_m g(X_m)/\nu_1\).

Taking \(m=1\) gives \(1\in S_0\). Let \(i_2\) be the second
selected index. The first selected axis contributes \(k-r\)
pairs in Lemma~\ref{lem:inversions}, and the second contributes
\(k-i_2-r+2\). Thus \(i_2-1\ge k-2r+2\).
For \(m=i_2-1\) inequality \eqref{eq:prefix} gives \(d>b_m\).
When \(k\ge2r,\ r\ge2\), we have \(m\ge\ceil{k/r}\),
contrary to Lemma~\ref{lem:last}. This excludes \(h=1\).
\end{proof}

\section{A matrix identity for all optimal rates}\label{sec:matrix}

The optimality equations give an exact test for every rate, including its multiplicity, when
the cost satisfies \eqref{eq:gap}. Work on the active space
in Theorem~\ref{thm:rigid}. Use the multipliers of
Proposition~\ref{prop:mult}, and write
\[
 Y=VV^*,\quad V\in\F^{k\times h},\quad W=N^{-1}V,\quad
 L=V^*N^{-1}V,\qquad
 \Phi(y)=D^{-1/2}U^*(y+X)^{-1}V .
\]
In resolvents we suppress the identity matrix.
Define the \(h\)-by-\(h\) rational matrix
\(\Theta(y)=I-V^*(y+X)^{-1}W\).
For real \(y>0\) this is the adjoint of the usual half-plane
inner realization in \cite[Eq.~(2.27)]{potapov}.
We derive the formula needed here, including its positive
matrix factor.

\begin{thm}[Contact at the optimal rates]\label{thm:matrix}
For every \(y\ge1\) one has
\[
 \Phi(y)^*\Phi(y)\le f(y)I_h,\qquad
 \dim\ker\big(f(y)I_h-\Phi(y)^*\Phi(y)\big)=\dim\ker(X-yI).
\]
For \(y>1\), with \(H=2W^*\mathrm D g_X[N]W>0\), the identity is
\begin{equation}\label{eq:matrix}
 f(y)I_h-\Phi(y)^*\Phi(y)
 =\Theta(y)\left(f(y)I_h+\frac{H}{y-1}+J_f(y)\right)\Theta(y)^* .
\end{equation}
If \(\mu\) is the measure for \(f=\int f_\theta\dd\mu(\theta)\)
in Section~\ref{sec:reduce}, then
\[
 J_f(y)=2\int_{[0,1]}
 \frac{\theta^2 W^*A_\theta^{-1}N A_\theta^{-1}W}
      {\theta+(1-\theta)y}\dd\mu(\theta),
 \qquad A_\theta=\theta I+(1-\theta)X .
\]
In particular the middle factors in \eqref{eq:matrix} are
\[
 I_h+\frac{2L}{y-1}\quad(f=1),\qquad
 \frac y2 I_h+L+\frac{L^2}{y-1}\quad(f(x)=x/2).
\]
At the endpoint the determinant of the defect vanishes to
order \(h\). At any other rate of multiplicity \(m\) it vanishes
to order \(2m\).
\end{thm}

\begin{proof}
First take \(y>1\) outside the spectrum of \(X\) and put
\(R=(y-X)^{-1},\ R_+=(y+X)^{-1}\).
The equality \(\ac XN=VV^*\) gives
\[
 R VV^* R_+=RN-NR_+,\qquad
 \Theta^{-1}=I+W^*RV,\qquad
 \det\Theta=\frac{\det(y-X)}{\det(y+X)}.
\]
The inverse follows by multiplication. For the determinant use
\(X-WV^*=-N^{-1}XN\).
Writing \(\Theta^{-*}=(\Theta^{-1})^*\), we obtain
\[
 \Theta^{-1}\Theta^{-*}=I+2yW^*RNRW,\qquad
 \Phi\Theta^{-*}=D^{1/2}U^*RW .
\]
For the second identity use \(R_+V\Theta^{-*}=NRW\)
and \(U^*N=DU^*\). Thus conjugating the left side of
\eqref{eq:matrix} by \(\Theta^{-1}\) gives
\[
 f(y)I_h+W^*R\big(2g(y)N-NUU^*\big)RW .
\]

Write \(g^{[1]}(y,X)\) for the divided difference in the
spectral calculus. Since \(YQ=0\),
\(NUU^*=2Ng(X)+NQX-XNQ\). Consequently
\[
 R\big(2g(y)N-NUU^*\big)R
   =2RN g^{[1]}(y,X)+R NQ-NQ R .
\]
For \(g_\theta(x)=xf_\theta(x)\) one has
\begin{equation}\label{eq:divided}
 RN g_\theta^{[1]}(y,X)
 =R\,\mathrm D(g_\theta)_X[N]
  +\frac{\theta^2}{\theta+(1-\theta)y}
      A_\theta^{-1}N A_\theta^{-1}.
\end{equation}
Indeed for \(\theta<1\) the scalar divided difference at \(u,v\)
is
\((1-\theta^2/((\theta+(1-\theta)u)(\theta+(1-\theta)v)))/(1-\theta)\).
Use this formula on the entries in an eigenbasis of \(X\).
At \(\theta=1\) use continuity. Integration of
\eqref{eq:divided} gives the \(J_f\) term after multiplication
by \(2W^*,W\). The remaining terms are
\[
 W^*(R E-RQN-NQR)W=\frac{W^*E W}{y-1}
                  =\frac{H}{y-1},
\]
because \(NW=V,\ QV=0,\ XE=E\).
The positivity of \(H\) follows from the proof of
Proposition~\ref{prop:mult}. For \(f(x)=b x\) use
\(H=2bL^2\). This proves \eqref{eq:matrix}.

Both sides extend continuously to every \(y>1\). At a rate
\(y\), the map \(V^*\) is injective on \(\ker(X-yI)\),
and its image there is annihilated by \(\Theta(y)^*\).
This follows from \((y+X)^{-1}VV^*u=Nu\) for \(Xu=yu\).
The determinant formula gives the reverse dimension bound
since the order of a determinant zero is at least the nullity.
The middle factor in \eqref{eq:matrix} is positive definite,
so the kernel dimension and the interior vanishing orders follow.
Finally \(\Theta(1)=0\) because the rate \(1\) has multiplicity
\(h\). The matrix \(\Theta(y)/(y-1)\) has an invertible limit at
\(1\) by its determinant. The defect divided by \(y-1\) therefore
has a positive definite limit, proving both endpoint assertions.
\end{proof}

Taking the trace in \(N^{-1}Y=N^{-1}XN+X\) gives
\(\tr L=2\tr X\). In particular, for one input and \(f=1\)
the middle factor is \(1+4\tr X/(y-1)\).

\section{The first three scalar thresholds}\label{sec:univ}

We return to an arbitrary positive operator monotone \(f\).
Write \(b_n=d_f(1,n)\). We will show that the available \(r\)
inputs give the same thresholds as \(r\) independent scalar
systems through \(k=3r\), and determine the forced scalar
summands in every optimal design.

\subsection{The scalar interpolant}
For \(1\le x_1<\cdots<x_n\), let
\[
 \ell_i=\prod_{j\ne i}\frac{x_i+x_j}{|x_i-x_j|},\quad
 T_{ij}=\frac{4x_ix_j\ell_i\ell_j\sqrt{f(x_i)f(x_j)}}{x_i+x_j},
 \quad \mu_i=\sum_jT_{ij},\quad F=\sum_i\mu_i .
\]
Then \(b_n=\min F\). Indeed, for
\(G=[1/(x_i+x_j)]\) and \(c_i=\sigma_i\sqrt{f(x_i)}\),
\(\sigma_i=(-1)^{i-1}\), the Cauchy inverse gives
\(T=\diag(c_i)G^{-1}\diag(c_i)\).
At fixed rates we take \(U_i\) positive by phase changes.
The constraint in \eqref{eq:finite} is
\[
 \diag(U_i^2)\ge\diag(\sigma_i)T\diag(\sigma_i).
\]
Testing on \(\sigma\) gives the bound \(F\). The weights
\(U_i^2=\mu_i\) attain it since \(\diag(\mu_i)-T\) is a graph
Laplacian with positive edge weights. Equality forces these
weights by annihilation of the test vector.
At a minimum \(x_1=1\) since scaling the rates down strictly
decreases \(F\).

Fix a scalar minimizer, write \(d=b_n\), and put
\[
 B(y)=\prod_i\frac{y-x_i}{y+x_i},\qquad
 R(y)=\sum_i\frac{\mu_i/c_i}{y+x_i}.
\]
Since \(G^{-1}c=(\mu_i/c_i)_i\), we have \(R(x_i)=c_i\).
In Theorem~\ref{thm:matrix} the gap condition is empty for
one input. We may use \(V_i=U_i/c_i\). Indeed \(QV=0\)
by the interpolation equations, \(\ker Q\) is one dimensional,
and \(\calC_X(VV^*)U=U\) fixes the normalization.
Thus \(\Phi=R,\ \Theta=B\), and
\begin{equation}\label{eq:qscalar}
 f(y)-R(y)^2=B(y)^2 q_f(y),\qquad
 q_f(y)=f(y)+\frac{H}{y-1}+J_f(y),\qquad H>0 .
\end{equation}
The interior contact and the limit at \(1\) give
\begin{equation}\label{eq:derivn}
 f'(x_i)=2c_iR'(x_i)\quad(i>1),\qquad
 H=4\ell_1^2\big(f'(1)-2c_1R'(1)\big).
\end{equation}

\subsection{Equality in the projection bound}
Let \(w_y(t)=\ee^{-yt}/\sqrt{f(y)}\),
\(\psi_y=\sqrt d\,w_y\), and define
\[
 \W=\spn\{\psi_{x_i}\},\quad
 \varphi=\sum_i(\mu_i/d)\sigma_i\psi_{x_i},\qquad
 V_0=\W\ominus\F\varphi .
\]
Then \(\ip{\psi_y}{\varphi}=R(y)/\sqrt{f(y)}\)
and \(\norm\varphi=1\). Write \(P_L\) for orthogonal
projection onto a subspace \(L\).
The Schur complement at a rate \(x\) in the Cauchy Gram
matrix multiplies the kernel at \(y,u\) by
\((y-x)(u-x)/((y+x)(u+x))\). Iterating gives, for
\(z_y=(I-P_{\W})\psi_y\),
\begin{equation}\label{eq:res}
 \ip{z_y}{z_u}=B(y)B(u)\ip{\psi_y}{\psi_u}.
\end{equation}
In particular \(h_y=(I-P_{V_0})\psi_y\) satisfies
\begin{equation}\label{eq:omit}
 \norm{h_y}^2=
 \frac{R(y)^2}{f(y)}+\frac{d B(y)^2}{2yf(y)} .
\end{equation}

\begin{lem}\label{lem:split}
Suppose \(d\le 2H\) for the scalar minimizer above.
Let \(k=(n-1)r+p\), \(1\le p\le r\). Then \(d_f(r,k)=b_n\).
Every minimizing matrix measure splits, in an orthonormal basis
of inputs, into at least \(p\) copies of the specified scalar
measure \(\sum_i\mu_i\delta_{x_i}\) and a remaining design.
In particular the scalar measure is unique.
\end{lem}
\begin{proof}
By \eqref{eq:qscalar} and \eqref{eq:omit},
\(\norm{h_y}\le1\) with equality exactly at the scalar
rates, since \(2y q_f(y)>2H\) for \(y>1\).
There \(h_{x_i}=\sigma_i\varphi\).
For a design of cost at most \(d\), set
\(\dd A=\dd\Sigma/d\) and
\(T=\int \psi_y\psi_y^*\otimes\dd A(y)\).
Its compression to \(V_0^\perp\otimes\F^r\) is bounded by
\(I\otimes\int\dd A\le I\).
With budget strictly below \(d\) this bound is strict, allowing
at most \((n-1)r\) eigenvalues at least one. Direct sums give
the matching cost.

At equality the spectral space of \(T\) in \([1,\infty)\)
meets \(V_0^\perp\otimes\F^r\) in dimension at least \(p\).
Every vector \(\xi\) in this intersection satisfies
\(T\xi=\xi\) and attains equality in the compression bound.
Write \(\dd A(y)=A_y\dd\tau(y)\), with \(\tau=\tr A\).
The nonnegative integrand
\[
 \ip{\xi}{\big((I-h_yh_y^*)\otimes A_y\big)\xi}
\]
has integral zero. Away from the scalar rates this forces
\((I\otimes A_y)\xi=0\) almost everywhere. At each scalar
rate this vector belongs to \(\varphi\otimes\F^r\).
Since \((I\otimes\int\dd A)\xi=\xi\), we have
\(\xi=\varphi\otimes u\). Now \(T\xi=\xi\) and independence
of the \(\psi_{x_i}\) give
\[
 A(\{x_i\})u=(\mu_i/d)u .
\]
All other mass annihilates \(u\). The space of these vectors
has dimension at least \(p\), giving the stated summands.
Taking \(r=1\) proves uniqueness.
\end{proof}

After removing \(p\) copies, the remaining \(r-p\) inputs
must provide at least \((n-1)(r-p)\) eigenvalues at least
one within the same budget. This condition also suffices,
since each scalar copy provides exactly \(n\) such eigenvalues.

\subsection{Bounds for the contact coefficient}
Normalize \(f(1)=1\), which scales \(d,H\) together.
For \(1\le a<b\) put \(v=f(b)/f(a)\), \(w=b/a\) and
\(m=(v-1)/(w-1)\). Write \(e(x)=xf'(x)/f(x)\).
Then
\begin{equation}\label{eq:elastic}
 1\le v\le w,\qquad m\le e(a),\qquad
 m\le e(b)\le wm/v\le1 .
\end{equation}
Use the integral representation for \(F_0(u)=f(au)/f(a)\).
The measure has mass one. The bound on \(e(b)\) from above
and \(m\le e(a)\) follow from concavity and \(F_0(u)\le u\)
for \(u\ge1\). For the other bound put
\(m_\theta=\theta/(\theta+(1-\theta)w)\).
We have \(w f_\theta'(w)=f_\theta(w)m_\theta\) and
\(f_\theta(w)=1+(w-1)m_\theta\).
Thus \(wF_0'(w)-F_0(w)m\) is \((w-1)\) times the variance
of \(m_\theta\).

To evaluate the derivatives in \eqref{eq:derivn} we use
\begin{equation}\label{eq:partial}
 \frac{R(y)}{B(y)}
       =(-1)^{n-1}\sum_j\frac{2x_j\ell_j\sqrt{f(x_j)}}{y-x_j},
\end{equation}
as seen from the residues and decay at infinity.
For \(n=1\) we have \(d=2\) and \(H\ge4\).
For \(n=2\) put \(x_2=s,\ p=\sqrt{f(s)},\ \ell=\ell_1=\ell_2\).
Equations \eqref{eq:derivn} and \eqref{eq:partial} give
\[
 \begin{aligned}
 e(s)&=-1+\frac{4s}{s^2-1}+\frac{2}{(s-1)p},\\
 d/(2\ell^2)&=1+sp^2+\frac{4sp}{s+1},\\
 H/(4\ell^2)&=f'(1)+1+\frac{4s}{s^2-1}+\frac{2sp}{s-1}.
 \end{aligned}
\]
By \eqref{eq:elastic}, \(p^2\le1+(s-1)e(s)\).
Using this bound and \(p\ge1\), we get
\[
 \begin{aligned}
 \frac{2H-d}{2\ell^2}
 &\ge 3+\frac{16s}{s^2-1}+\frac{8s}{s-1}+s^2-8s\\
 &>(s-4)^2-5+24/s>0 .
 \end{aligned}
\]
For the last step use the tangent \(24/s\ge6-3(s-4)/2\).

At \(n=3\) write
\[
 x=(1,s,sz),\quad t=sz,\quad
 \sqrt{f(s)}=p,\quad\sqrt{f(t)}=p q,\qquad
 m=\frac{p^2-1}{s-1},\quad j=\frac{q^2-1}{z-1}.
\]
Define
\[
 a=\frac{s+1}{s-1},\quad b=\frac{t+1}{t-1},\quad
 c=\frac{z+1}{z-1},\quad u=\frac cb,\qquad v=\frac ca .
\]
Then \(\ell_1=ab,\ \ell_2/\ell_1=u,\ \ell_3/\ell_1=v\).
Using \eqref{eq:derivn} and \eqref{eq:partial} once more gives
\begin{equation}\label{eq:three}
 \begin{aligned}
 e=e(s)&=-1+\frac{4s}{s^2-1}-\frac{4z}{z^2-1}
         +\frac{2}{u(s-1)p}-\frac{2vzq}{u(z-1)},\\
 l=e(t)&=-1+\frac{4t}{t^2-1}+\frac{4z}{z^2-1}
         +\frac{2}{v(t-1)pq}+\frac{2u}{v(z-1)q},\\
 h_0&=m+1+\frac{4s}{s^2-1}+\frac{4t}{t^2-1}
             +\frac{2usp}{s-1}+\frac{2vtpq}{t-1},\\
 G_0&=1+su^2p^2+tv^2p^2q^2
             +\frac{4sup}{1+s}+\frac{4tvpq}{1+t}
             +\frac{4tuvp^2q}{1+z}.
 \end{aligned}
\end{equation}
Here \(H\ge4\ell_1^2 h_0\) by \(f'(1)\ge m\), and
\(d=2\ell_1^2G_0\). By \eqref{eq:elastic} the following seven
quantities are nonnegative.
\begin{equation}\label{eq:seven}
 s-p^2,\qquad z-q^2,\qquad e-m,\qquad sm/p^2-e,\qquad
 l-j,\qquad zj/q^2-l,\qquad e-j .
\end{equation}

These constraints put \((s,z,p,q)\) in
\([1,7]\times[2,34]\times[1,3]\times[1,6]\).
Indeed \(0\le e,l\le1\). The formula for \(l\) implies
\(4z/(z^2-1)<2\), so \(z>2\). Since \(u>1\), we have
\(e<-1+4s/(s^2-1)+2/(s-1)\), forcing \(s<7\).
If \(z\ge34\), then
\[
 0\le l<-1+\frac8{z-1}+\frac{4a}{(z-1)q}
 \quad\Longrightarrow\quad q/a<4/(z-9)<1/5 .
\]
Hence \(s<3/2\). Using \(v/u=b/a,\ b<2,\ z/(z-1)<2\)
in the formula for \(e\) now gives
\(e>-1+24/5-1-8/5>1\), a contradiction.
Finally \(p^2\le s\) and \(q^2\le z\).

The integer calculation in Appendix~\ref{app:three} shows that
\eqref{eq:seven} implies \(4h_0-G_0>0\) on this box for
\(s>1\). Thus \(d<2H\) at order three as well.

\begin{proof}[Proof of Theorem~\ref{thm:univ}]
Apply Lemma~\ref{lem:split} at each of the three orders.
For \(r\ge2\) a direct sum of scalar designs already attains
the minimum whenever \(k\le3r\), excluding \eqref{eq:gap}.
This also completes the multiplicity assertion of
Theorem~\ref{thm:rigid}.
\end{proof}

\section{The unweighted Gramian and its second curve}\label{sec:scalar}

For the unweighted problem take \(f=1\) and put
\(d=d_n=d_1(1,n)\). Use the scalar notation of
Section~\ref{sec:univ}. In particular
\(w_y(t)=\ee^{-yt}\), \(\psi_y=\sqrt d\,w_y\).
For example the two-site formula gives
\[
 F(1,x)=\frac{2(x+1)(x^2+6x+1)}{(x-1)^2},\qquad
 x_2=3+2\sqrt3,\qquad d_2=20+12\sqrt3 .
\]
For a minimizing list set \(S=\sum_i x_i\). By
Theorem~\ref{thm:matrix} we have
\begin{equation}\label{eq:pell}
 1-R(y)^2=\frac{y+4S-1}{y-1}B(y)^2,\qquad
 R(y)=\sum_i\frac{\sigma_i\mu_i}{y+x_i}.
\end{equation}
This rational identity also follows by clearing denominators.
The numerator of \(1-R^2\) has a zero at \(1\) and double
zeros at the other rates by \eqref{eq:derivn}. Comparing
the two leading coefficients at infinity fixes the last factor.

Let \(\HH=L^2(0,\infty;\F)\). Put \(V=V_0\) from
Section~\ref{sec:univ} and define
\[
 e_y=\sqrt{2y}\,w_y,\qquad
 \chi_y=\sqrt{d\,\frac{y-1}{y+4S-1}}\,w_y,\qquad
 T_0=\sum_i (\mu_i/d)\psi_{x_i}\psi_{x_i}^* .
\]
Then \(T_0\) has eigenvalue \(1\) on \(\varphi\)
and is strictly above the identity on \(V\). Simplicity
of the least positive eigenvalue follows from the scalar
Laplacian calculation. Use \eqref{eq:res} for \(z_y\)
and note that \(R(y)^2<1\) away from the scalar rates.
Consequently, away from the nodes, the vectors
\(z_y/\sqrt{1-R(y)^2}\) have, up to individual signs,
the Gram matrix of the \(\chi_y\).
The second curve extends continuously to all nodes, including
\(\chi_1=0\).

\subsection*{A necessary second count}
Let \(A_y\ge0\) be finitely many \(r\)-by-\(r\) weights
with \(\sum_y A_y<I_r\). Put
\[
 T=\sum_y\psi_y\psi_y^*\otimes A_y,\qquad
 Z=\sum_y\chi_y\chi_y^*\otimes A_y .
\]
Write \(i_+(H)\) for the positive index of a Hermitian form.
The largest possible \(i_+(T-I)\) is \(a_n(r)\).
Indeed the weights \(d A_y\) have total cost below \(d\).
Conversely a system with \(g\) Gramian eigenvalues strictly above
\(1/d\) gives a cost strictly below \(d\) at index \(g\)
by scaling. Lemma~\ref{lem:compression} gives a finite system
there, and a slight increase of the input makes the Gramian
inequality strict while preserving the strict budget.

Let \(g=i_+(T-I)\) and \(b=i_+(Z-I)\). Then
\begin{equation}\label{eq:second}
 b\ge g-(n-1)r .
\end{equation}
To prove this compress off \(V\otimes\F^r\). The remaining
feature vector at \(y\) is \(R(y)\varphi+z_y\), whose outer
product is bounded above by
\[
 \varphi\varphi^*+\frac{z_yz_y^*}{1-R(y)^2}.
\]
This is Cauchy--Schwarz, with only the first term used at a node.
After summing, the first block is strictly below the identity.
The other block has the spectrum of the corresponding sum for
\(\chi_y\) away from the nodes, apart from zeros. Restoring omitted
terms can only increase the count. The codimension gives
\eqref{eq:second}.

\section{A sufficient test for two inputs}\label{sec:couple}

We prove the form of the inertia construction
of \cite[Proposition~15.1]{elliptic} needed for the present kernel.

\begin{lem}\label{lem:extension}
Suppose positive scalar masses \(m_j\) at \(y_j\ge1\) have
sum below \(d\). If
\begin{equation}\label{eq:tests}
 \lambda_{n-1}\left(\sum_j m_j w_{y_j}w_{y_j}^*\right)>1,\qquad
 \lambda_1\left(\sum_j m_j\frac{y_j-1}{y_j+4S-1}
                       w_{y_j}w_{y_j}^*\right)>1 ,
\end{equation}
where \(n\ge2\), then \(a_n(2)\ge 2n-1\).
\end{lem}
\begin{proof}
The weights \(\omega_j^2=m_j/d\) give scalar \(T,Z\) with
\(g=n-1\) by the scalar optimum and \(b\ge1\).
By a small decrease in mass and a small change of the rates
we may suppose that no \(y_j\) is a scalar node and that \(T-I\)
is invertible, keeping the strict inequalities.
We work on the joint finite span of the rate vectors and \(\W\).

Let \(J\) be inclusion of \(V\) and put \(\Pi_1=I-P_V\),
\(a_j=R(y_j)\), \(D_0=\diag(1-a_j^2)\). Define a real matrix
\(H\) by its columns
\[
 H_j=\omega_j(a_j\Pi_1\psi_{y_j}-\varphi).
\]
On pairs \((v,u)\) with \(v\in V\) consider the form
\[
 q(v,u)=(Jv+Hu)^*(I-T)^{-1}(Jv+Hu)-u^*D_0u .
\]
It has positive index \(b\). In fact eliminate the first block of
\[
 \begin{pmatrix}T-I&J&H\\ J^*&0&0\\ H^*&0&-D_0\end{pmatrix}
\]
to get positive index \(g+i_+(q)\). Eliminating the last block
first adds \(HD_0^{-1}H^*\) to \(T-I\). Pairing \(V\) with the
middle block adds \(n-1\) positive directions and leaves just
the compression to \(V^\perp\). This follows from the zero
upper left block of
\(\left(\begin{smallmatrix}A&I\\I&0\end{smallmatrix}\right)^{-1}\).
On \(V^\perp\) the remaining form is
\[
 \Big(\sum_j\omega_j^2\Big)\varphi\varphi^*
   +\sum_j\frac{\omega_j^2 z_{y_j}z_{y_j}^*}{1-a_j^2}-I .
\]
The mixed terms cancel. Its positive index is \(b\) by
\eqref{eq:pell} and the residual Gram formula. This proves the count.

Choose a real pair with \(q(v,u)>0\). Write \(p_i=\mu_i/d\).
There are real numbers \(c_i\) satisfying
\begin{align*}
 \sum_i\sigma_i\sqrt{p_i}\psi_{x_i}c_i+
     \sum_j a_j u_j\omega_j\psi_{y_j}&=Jv+Hu,\\
 \sum_i\sqrt{p_i}c_i&=-\sum_j u_j\omega_j .
\end{align*}
In the first equation the components outside \(\W\) agree, so
the basis of \(\W\) gives the \(c_i\). Pairing with \(\varphi\)
gives the second equation.

Take two-component columns
\[
 (\sqrt{p_i},\epsilon c_i)^{\mathsf T}\ \text{at }x_i,\qquad
 (\epsilon u_j,\omega_j)^{\mathsf T}\ \text{at }y_j ,
\]
and divide every first coordinate by
\(\sqrt{1+\epsilon^2\norm u^2}\).
The sum of their outer products is diagonal with first entry one
and second entry below one for small \(\epsilon\).
Use their outer products as weights with the \(\psi\) curve.
Subtract the identity and eliminate the old second block
\(T-I+O(\epsilon^2)\). The new block starts at \(T_0-I\).
On \(\varphi\) its coefficient of \(\epsilon^2\) is \(q(v,u)\).
The normalization contributes \(-\norm u^2\), the added sites
give \(\sum_j a_j^2u_j^2\), and the first-order coupling column
is \(Jv+Hu\). The new block is even in \(\epsilon\), so eliminating
the complement of its simple kernel changes the kernel entry
by \(O(\epsilon^4)\). Thus the two blocks provide \(g+n=2n-1\)
strict directions. A final common decrease gives a strict budget.
\end{proof}

For the second test a convenient unit vector is \(e_Y\). Its
Rayleigh quotient is
\begin{equation}\label{eq:ray}
 \sum_j m_j\frac{2Y(y_j-1)}
                   {(y_j+Y)^2(y_j+4S-1)} .
\end{equation}
In particular an atom at \(Y=1+2\sqrt S\) contributes its mass
divided by \(2Y^2\).
In constructing a list of mass exactly \(d\), we may first satisfy
the first test with equality on an \((n-1)\)-dimensional block
and use a positive extra mass to obtain a strict second test.
Move a small amount from that atom to increase all masses of
the first block proportionally, then decrease the whole list
slightly. Both tests and the budget are now strict.

\section{The finite Gramian tests}\label{sec:finite}

\subsection{Enclosing the scalar minimum}
Use the free variables \(s_i=\log x_i\), \(i>1\), with \(x_1=1\).
On \(0<s_2<\cdots<s_n\) the Hessian of \(F\) satisfies
\begin{equation}\label{eq:hessian}
 \nabla^2 F\ge 8 I .
\end{equation}
Indeed each factor \(\coth(|s_i-s_j|/2)\) has convex logarithm.
For \(i\ne j\), combining the two factors involving this pair
with \(1/(x_i+x_j)\) leaves in the logarithm, up to affine terms,
\(\log\cosh((s_i-s_j)/2)-2\log|\sinh((s_i-s_j)/2)|\),
which is convex. In \(T_{ii}=2x_i\ell_i^2\) the fixed endpoint
contributes \(2\cosh(s_i)/\sinh^2(s_i)\ge4/x_i\) to the
\(ii\) entry of the log Hessian as a separate positive term.
Since \(T_{ii}\ge2x_i\), summing gives \eqref{eq:hessian}.

For a rational trial list \(\widehat x\), write
\(\widehat S=\sum_i\widehat x_i\), \(\widehat F=F(\widehat x)\).
Strong convexity gives
\[
 \norm{\widehat s-s}\le\norm{\nabla F(\widehat s)}/8,\qquad
 \widehat F-\norm{\nabla F(\widehat s)}^2/16\le d_n\le\widehat F .
\]
The notation for \(F\) here indicates the coordinates of
differentiation. Use the lists in \texttt{gramian\_nodes.txt},
one per order from \(2\) to \(26\), with \(1\) prepended and all
stored integers divided by \(10^{40}\) before use.
For \(n=1\) use just \(1\).
The following rational checks include the rounding allowance.
\begin{align}
 \max_{i>1}|\partial_{s_i}F(\widehat s)|&<10^{-18}
                         &&(2\le n\le26),\label{eq:smallgrad}\\
 d_n^-=\widehat F-10^{-30}&<d_n\le\widehat F,&
 S^-=(1-10^{-16})\widehat S&<S<S^+=(1+10^{-16})\widehat S .
 \label{eq:boxes}
\end{align}
The second line follows from the first by \eqref{eq:hessian}.
For the derivative test one can use either
\begin{align*}
 \partial_{s_i}F
 &=\sum_j \frac{2x_j T_{ij}}{x_i+x_j}
   -\sum_{j\ne i}\frac{4x_ix_j(\mu_i+\mu_j)}{x_i^2-x_j^2}\\
 &=2x_i c_i\sum_j\frac{c_j}{(x_i+x_j)^2},\qquad
 c=G^{-1}\sigma .
\end{align*}
The derivative uses every term of the row sum, including
the diagonal in the first sum.

\subsection{The small orders}
For \(n=1,2,3\) the trials give \(\widehat F<8S^-\).
Since \(\norm{\chi_y}^2=d_n(y-1)/(2y(y+4S-1))<d_n/(8S)\),
the second count in \eqref{eq:second} is zero.
Thus \(a_n(r)\le(n-1)r\). Direct sums of scalar systems at
order \(n-1\) give equality, with the zero count understood
at \(n=1\).

For \(n=4\) we obtain \(d_4^->1184.6,\ S^+<128\).

\begin{ex}[A seven-state system]\label{ex:seven}
Take
\[
 \begin{split}
 100X&=\diag(100,100,212,593,1013,2673,11684),\\
 100U^{\mathsf T}
 &=\begin{pmatrix}
 787&-212&1131&-513&1132&-1992&2095\\
 700&291&1068&768&1367&2555&1069
 \end{pmatrix}.
 \end{split}
\]
For \(\eta=1/25000\) and \(a=5923/5\), these matrices satisfy
\[
 M>(1+\eta) I_7,\qquad U^{\mathsf T}U<a(1-\eta)I_2 .
\]
Indeed \(M_{ij}=(UU^{\mathsf T})_{ij}/(x_i+x_j)\).
In the displayed order the successive pivots of the two
positive differences, multiplied by \(10^6\) and rounded down,
are
\[
 (54468410,5418863,5440168,1910928,1746500,14837,2),
 \qquad (37016,4134).
\]
The file \texttt{seven.py} computes the pivots and also checks
them by permutation expansions of the leading minors.
Since \(a<d_4\), dividing the input by \(\sqrt{a(1-\eta)}\)
gives an admissible system with seventh eigenvalue greater
than \(L_1(4)\).
\end{ex}

\begin{ex}[Seven heat modes on a square torus]\label{ex:heat}
Restrict \(X=-\Delta/100\) on \((\R/2\pi\Z)^2\) to the seven
orthonormal Fourier modes indexed by the Gaussian integers
\[
 10,\quad 10\ii,\quad 14+4\ii,\quad 23+8\ii,\quad
 23+22\ii,\quad 39+34\ii,\quad 108+5\ii .
\]
Normalized cosines give the real version. The squared moduli give
\[
 100X=\diag(100,100,212,593,1013,2677,11689).
\]
Only the last two rates differ from Example~\ref{ex:seven}.
The lower bound \(X\ge I\) holds on this invariant subspace.
The full torus also has slower modes and a zero mode.

Let \(B=100U^{\mathsf T}\) be the integer array in
Example~\ref{ex:seven}. Use the input
\(\widetilde U=B^{\mathsf T}/(100\sqrt\kappa)\),
where \(\kappa=(5923/5)(1-1/25000)\).
Then \(\|\widetilde U\|<1\). For the displayed integers
\(R_i=100x_i\), the Gramian has entries
\[
 \widetilde M_{ij}=\frac{(B^{\mathsf T}B)_{ij}}{100\kappa(R_i+R_j)} .
\]
Rational Schur complements and the scalar bound
\eqref{eq:hessian} give
\[
 \begin{aligned}
 0.00084423945548173056
   &<\lambda_7(\widetilde M)\le 0.00084423945548173057,\\
 0.00084413239383892222
   &<L_1(4)<0.00084413239383892223 .
 \end{aligned}
\]
With independent inputs, one scalar system must supply at least
four of the seven directions. Even when both scalar systems may
choose arbitrary rates at least one, their best seventh eigenvalue
is \(L_1(4)\). The displayed system exceeds this benchmark by
approximately \(0.012683\%\). Its worst unit-target energy from
zero in the infinite-horizon limit is \(1/\lambda_7(\widetilde M)
\approx1184.4981\). The independent optimum with free rates is
\(1/L_1(4)\approx1184.6483\). The exact value of \(L_2(7)\)
remains open. The file \texttt{check\_gaussian\_modes.py}
verifies both enclosures.
\end{ex}

The following simpler three-rate test illustrates Lemma~\ref{lem:extension}.
Take
\[
 (y_1,y_2,y_3)=(1,6,26),\qquad (m_1,m_2,m_3)=(14,89,1080).
\]
The three pivots of
\([1/(y_i+y_j)]-\diag(1/m_i)\) are
\[
 \frac37,\qquad \frac{61}{2492},\qquad
 \frac{3360017}{6659677440}.
\]
At \(Y=25\), \eqref{eq:ray} with \(128\) in place of \(S\)
is \(25992864750/25701874847>1.01\).
The budget is \(1183\), so Lemma~\ref{lem:extension} applies.

For \(5\le n\le25\) take the trial rates of order \(n-1\)
with their exact row sums. Their Gramian is at least the identity.
Add \(d_n^--\widehat F_{n-1}\) at \(Y=1+\floor{2\sqrt{S^+}}\).
This mass is positive. At every order in the stated range
the value in \eqref{eq:ray}, using \(S^+\) for \(S\), exceeds
\(109/100\). The lower test at order five exceeds
\(1.0984\). The adjustment after \eqref{eq:ray} proves both
strict inequalities. Finally \(d_{26}^->4.7\cdot10^9\).

\subsection{Reproduction}
The verification programs and data are in \texttt{anc/}.
From the source directory, \texttt{python3 -B anc/verify.py}
runs the checks and compares their output with the reference files.
The integer list can also be generated successively from the
one-point list. Start order \(n\) by prepending \(1\) to twice
the preceding list. Solve the Newton equation
\(\nabla^2 F\,v=-\nabla F\) in the free log variables and set
\(v_1=0\). For the first \(H\) in \(2,4,8,\ldots\) such that
\(\norm v_\infty<H/2\) and order is preserved, replace each
\(x_i\) by \(x_i(H+v_i)/(H-v_i)\) rounded to \(40\) decimal places.
Stop after the update for which the initial free gradient has
maximum absolute entry below \(10^{-24}\).
The file \texttt{recur.py} uses 80-digit decimal arithmetic for
these proposals. The proof uses only the resulting integers.

The file \texttt{verify\_nodes.py} checks the first derivative
formula and the inequalities by rational arithmetic.
The independent computation in \texttt{independent.py} uses
the gradient identity involving \(c\). For a proposed solution \(\tilde c\) it uses
\[
 \norm{\tilde c-c}_2\le
  \Big(\sum_i 2x_i\ell_i^2\Big)\norm{G\tilde c-\sigma}_2 ,
\]
from the trace of \(G^{-1}\). Integer divisions bound the residual
and all derivative errors. The program also checks the three
leading minors at order four and the second tests using site Gram
matrices. Neither verification uses convergence of the Newton iteration.

\section{The two-input construction at all higher orders}\label{sec:large}

Assume \(n\ge26\). Put \(s_i=\log x_i,\ z_i^0=\sqrt{2x_i}\ell_i\) and
\[
 C(t)=1/\cosh(t/2),\qquad
 b(t)=\sum_i z_i^0 C(t-s_i),\qquad
 \beta(t)=b(t)/\sqrt{8S}.
\]
Here \(z_i^0\) is a scalar.
We have \(T_{ij}=z_i^0 C(s_i-s_j)z_j^0\) and
\(\mu_i=z_i^0 b(s_i)\).
The partial fractions of \(R/B\) have residues
\((-1)^{n-1}2x_i\ell_i\) at the \(x_i\), since
\(R(x_i)=\sigma_i\).
Evaluating at \(-y\), using \(B(-y)=1/B(y)\) and \eqref{eq:pell},
gives
\begin{equation}\label{eq:profile}
 \beta(\log y)^2=\frac{y}{1+y}
                    -\frac{y}{4S}(1-B(y)^2),\qquad y>0 .
\end{equation}

In particular \(0<\beta<1\). Outside \([0,\log S]\), at distance
\(u\) from that interval, \(b\le 2\ee^{-u/2}\sqrt{8S}\)
by comparing each term with its nearer endpoint value.
Integrate \(b\) and use \(\int_\R C=2\pi\) to obtain
\[
 d_n=\sum_i z_i^0 b(s_i)
 \le\frac{8S(\log S+8)}{2\pi}.
\]
Thus \(n\ge26\) implies \(S>10^8\) by the bound on \(d_{26}\)
and Lemma~\ref{lem:last}.

Let \(M_*=x_n\) be the largest rate. The inequality
\(b(s_n)\ge z_n^0\) gives \(\ell_n^2<4S/M_*\).
On the other hand
\(\log\ell_n\ge2(S-M_*)/M_*\).
Since \(\ee^{4(u-1)}>4u\) for \(u\ge3/2\), we have
\(M_*>2S/3\).

Delete this largest rate and recompute the inverse row sums.
They are
\[
 m_i=z_i^0\big(b(s_i)-C(s_i-s_n)b(s_n)\big)\quad (i<n).
\]
Indeed the inverse of the retained principal matrix is the
Schur complement in \(G^{-1}\) at the last coordinate.
The alternating signs of the remaining coordinates are unchanged.
The omitted mass is exactly \(b(s_n)^2\).
Set \(m_n=0\) and assign the omitted mass to \(Y=1+2\sqrt S\).
This atom alone contributes
\begin{equation}\label{eq:added}
 \frac{b(s_n)^2}{2Y^2}
  =\frac{\beta(s_n)^2}{(1+1/(2\sqrt S))^2}>0.749
\end{equation}
to \eqref{eq:ray}, since \eqref{eq:profile} gives
\(\beta(s_n)^2\ge3/4-3/(2S)\).

For the other atoms let \(u=\log Y\),
\(c_i=C(u-s_i)\), \(\alpha_i=z_i^0/\sqrt{8S}\), and put
\[
 \tau_i=\frac{4S(x_i-1)}{x_i(x_i+4S-1)} .
\]
Their total contribution is
\begin{equation}\label{eq:other}
 \sum_i\alpha_i c_i^2\tau_i
  \big(\beta(s_i)-C(s_i-s_n)\beta(s_n)\big).
\end{equation}
We bound this sum using a local derivative of \(\beta\).
The function \(B(\ee^t)^2\) has modulus at most one in
\(|\operatorname{Im}t|<\pi/2\). Cauchy's inequalities on the
circle of radius one bound its first two derivatives by \(1,2\).
Since \(2\sqrt S<Y\le3\sqrt S\), \eqref{eq:profile} yields
\[
 \beta(u)^2\ge1-\frac5{4\sqrt S},\qquad
 (\beta^2)''(u)\le\frac1Y+\frac{5Y}{4S}<\frac5{\sqrt S},
 \qquad \beta''(u)\le\frac3{\sqrt S}.
\]
The identity \(C''=C/4-C^3/2\) gives
\begin{equation}\label{eq:third}
 \sum_i\alpha_i c_i^3=\beta(u)/2-2\beta''(u)
      \ge \frac12-\frac7{\sqrt S}.
\end{equation}

At a node, \eqref{eq:profile} and \(0\le\tau_i\le1\) give
\(\beta(s_i)\tau_i\ge1-2/x_i-x_i/(2S)\).
Using \(C(\log(a/b))=2\sqrt{ab}/(a+b)\), we have
\[
 c_i\left(\frac2{x_i}+\frac{x_i}{2S}+C(s_i-s_n)\right)
 \le \frac4{\sqrt Y}+\sqrt{Y/S}+4\sqrt{Y/M_*}
 \le14S^{-1/4}.
\]
Since \(c_i^2\ge c_i^3\) and \(\sum_i\alpha_i c_i=\beta(u)<1\),
\eqref{eq:other} is at least
\(\tfrac12-7/\sqrt S-14 S^{-1/4}>0.35\).
Together with \eqref{eq:added} this proves the strict second test.
The first block is the scalar design on the retained rates.
The adjustment after \eqref{eq:ray} and Lemma~\ref{lem:extension}
finish the construction for all \(n\ge26\).

\section{A common projection for two curves}\label{sec:proj}

An upper bound for the original Gramian can use both counts
in \eqref{eq:second}. Define \(J_y:\F^2\to\HH\oplus\HH\) by
\(J_y(a,b)=(a\psi_y,b\chi_y)\).
Suppose an \(n\)-dimensional subspace \(L\) satisfies
\begin{equation}\label{eq:proj}
 \norm{(I-P_L)J_y}\le1\qquad(y\ge1).
\end{equation}
The operator \(\sum_y J_yJ_y^*\otimes A_y\) is a reordering
of \(T\oplus Z\). Its compression to \(L^\perp\otimes\F^r\)
is bounded by \(I\otimes\sum_y A_y<I\). Hence
\(g+b\le nr\). Together with \eqref{eq:second} this gives
\(2g\le(2n-1)r\).

We verify \eqref{eq:proj} at \(4\le n\le7\).
Use the data of Appendix~\ref{app:space} and Table~\ref{tab:space}.
In that table \(D>d_n\) and \(1<S_*<S\), by
\eqref{eq:boxes}. Replacing \(d,S\) by \(D,S_*\) enlarges the
two columns of \(J_y\) separately, so it suffices to check the
larger columns.

\begin{table}[htbp]
\centering
\caption{Data for the simultaneous projections. The last two
columns give the number of final Bernstein intervals for the
diagonal entry and the reduced determinant.}\label{tab:space}
\begin{tabular}{rrrrrrcc}
\toprule
\(n\)&\(m\)&\(D\)&\(S_*\)&\(R_*\)&shift&diagonal&determinant\\
\midrule
4&5&1185&127&500&2&1&4\\
5&8&4154&387&200&2&1&5\\
6&9&12558&1047&1000&3&3&8\\
7&13&34125&2595&5000&3&9&14\\
\bottomrule
\end{tabular}
\end{table}

For an integer list \(q=(q_j)_{j=1}^m\), put
\(\rho_j=q_j^2/(2\cdot10^6)\). Use orthonormal vectors
\(b_j\) in \(\HH\) whose evaluations are
\[
 \ip{w_y}{b_j}=
 \frac{\sqrt{2\rho_j}}{y+\rho_j}
 \prod_{\ell<j}\frac{y-\rho_\ell}{y+\rho_\ell}
 =\frac{p_j(y)}{p(y)},\qquad
 p(y)=\prod_{\ell=1}^m(2\cdot10^6 y+q_\ell^2).
\]
To see orthonormality, multiplication of a Laplace transform
by \((y-a)/(y+a)\) is an isometry by Plancherel on the
imaginary axis. In time it subtracts convolution with
\(2a\ee^{-at}\) on the half-line. Remove common initial factors
in any inner product. Orthogonality then follows from evaluation
at the next zero. This also allows repeated poles.

Use \(q\) on the first copy and its cyclic left shift by
\(\floor{n/2}\) on the second. Form the \(2\)-by-\(2m\) matrix
\(V(y)\) with the first numerator row on the first copy and
the shifted numerator row on the second, each padded by zeros.
If \(B_*\) is the integer array in the appendix, let
\[
 C=\begin{pmatrix}R_* I_n\\ B_*\end{pmatrix},\qquad
 H=C^{\mathsf T}C,\qquad
 L=\ran C
\]
in the stated orthonormal coordinates.
It suffices to verify positivity of the polynomial matrix
\begin{equation}\label{eq:sign}
 \begin{split}
 A(y)={}&p(y)^2
   \begin{pmatrix}
     (2y-D)(y-1)&0\\
     0&2y(y+4S_*-1)-D(y-1)
   \end{pmatrix}\\
 &+2Dy(y-1)V(y)C H^{-1}C^{\mathsf T}V(y)^{\mathsf T}.
 \end{split}
\end{equation}
For \(y>1\), the contraction inequality follows by congruence
from \(A(y)\ge0\). Indeed the Gram matrix of the two unweighted
residuals is
\(I_2/(2y)-V C H^{-1}C^{\mathsf T}V^{\mathsf T}/p^2\).
This includes the full tail outside the \(2m\) coordinates.
Use continuity at \(1\).

For completeness we specify the sign test. At \(y=1+t\)
take \(A_{22}\) and \(\det A/t\), using the zero constant
term of the determinant before division. For \(P(t)=\sum_{i=0}^l a_i t^i\)
in either test, start with the list
\((i!(l-i)!a_i)_{i=0}^l\).
These are the Bernstein coefficients, up to a common factor,
of \((1-z)^lP(z/(1-z))\) on \([0,1]\).
Stop on a list of positive entries. Otherwise split at the
midpoint, repeatedly averaging adjacent entries to obtain
the two boundary lists in the usual subdivision triangle.
The counts of terminal lists in Table~\ref{tab:space} verify
strict positivity on the entire half-line. The implementation
in \texttt{positive\_spaces.py} uses integer scaling.
The second check, \texttt{schur\_interpolation.py}, evaluates
bordered determinants at integers, interpolates by differences,
and bounds Taylor remainders on dyadic intervals up to a final
ray with positive translated coefficients.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Theorem~\ref{thm:univ} settles \(n\le3\).
Section~\ref{sec:finite} also gives a short direct check for
the unweighted case.
Sections~\ref{sec:finite} and \ref{sec:large} supply \(2n-1\)
strict directions with two inputs for each \(n\ge4\).
Use \(\floor{r/2}\) such pairs and, for odd \(r\), one scalar
block of order \(n-1\). This gives the stated lower count.
The simultaneous projections give the matching upper count
through \(n=7\). Lemma~\ref{lem:last} gives
\(L_r(rn)=L_1(n)\) at every order, completing the proof.
\end{proof}

\subsection*{Scalar blocks forced at equality}
To count the scalar summands for an optimal design, we need the
closed threshold. We state the argument for general \(f\), so it
also applies to square roots.

\begin{prop}\label{prop:forced}
Use the scalar data of Section~\ref{sec:univ}, \(d=b_n\),
\(\psi_y=\sqrt{d/f(y)}\,\ee^{-y\,\cdot}\) and
\(\chi_y=\sqrt{d/q_f(y)}\,\ee^{-y\,\cdot}\) with \(\chi_1=0\).
Form an operator from \(\F^{m+s}\) into \(\HH^{m+s}\)
by using \(\psi_y\) in the first \(m\) coordinates and
\(\chi_y\) in the last \(s\), one vector per coordinate.
Assume \(m\ge0,\ s>0\) and that projection off one fixed
\(nm\)-dimensional space leaves operator norm uniformly
less than one. Write \(\alpha=m/s\).

Every measure of cost at most \(d\) providing at least \(k\)
eigenvalues at least one has at least
\begin{equation}\label{eq:forced}
 c_\alpha(k,r)=\max\{0,k-(n-1)r-\floor{\alpha(nr-k)}\}
\end{equation}
copies of the scalar minimizing measure as orthogonal summands.
\end{prop}

\begin{proof}
Use \(A=\Sigma/d\) and integrate the outer products of
\(\psi_y,\chi_y\) against \(\dd A\) as in Section~\ref{sec:scalar}.
Let \(g_0,b_0\) count the eigenvalues \emph{at least} one
of the resulting operators \(T,Z\).
The uniform bound gives \(m g_0+s b_0\le nmr\)
by the compression at the start of this section. Hence
\(b_0\le\floor{\alpha(nr-k)}\).

Intersect the spectral space of \(T\) in \([1,\infty)\)
with \(V_0^\perp\otimes\F^r\). The intersection has dimension
at least \(k-(n-1)r\). The proof of \eqref{eq:second} applies
with \(R(y)/\sqrt{f(y)}\) in place of \(R(y)\).
Indeed \eqref{eq:qscalar} and \eqref{eq:res} give a fixed
isometry between the closed spans of the normalized residuals
and the signed \(\chi_y\) off the scalar sites. Thus the
compression of \(T\) is dominated by the direct sum of a
contraction on \(\varphi\otimes\F^r\) and a second block
with at most \(b_0\) eigenvalues at least one.

Impose orthogonality to this second spectral space at a cost of
at most \(b_0\) dimensions. Every remaining vector must lie
in \(\varphi\otimes\F^r\) and be fixed by \(T\). For such a
vector \(\varphi\otimes u\),
\[
 \norm u^2=\int \frac{R(y)^2}{f(y)}\,u^*\dd A(y)u
             \le\int u^*\dd A(y)u\le\norm u^2 .
\]
Thus all mass off the scalar sites annihilates \(u\).
The coefficient argument of Lemma~\ref{lem:split} gives
the required copies.
\end{proof}

\begin{cor}\label{cor:sharp}
For \(4\le n\le7,\ r/2<p\le r,\ k=(n-1)r+p\),
every optimal measure for \(d_1(r,k)\) contains at least
\(2p-r\) copies of the scalar optimum of order \(n\).
This number is sharp.
\end{cor}
\begin{proof}
The minimum is \(d_n\) by Theorem~\ref{thm:main}.
In \eqref{eq:proj} the squared residual norm is at most
\(d_n/D<1\) for the original columns, by the enlarged constants
in Table~\ref{tab:space}. Take \(m=s=1\) above.
For sharpness combine \(2p-r\) scalar copies with \(r-p\)
two-input improvements at index \(2n-1\), each of cost
strictly below \(d_n\). The total mass has eigenvalue
\(d_n\) with multiplicity precisely \(2p-r\).
\end{proof}
\section{Application to differences of square roots}\label{sec:root}

For \(f(x)=x/2\), \(d_f(r,k)\) is the least
\(\norm{A-B}\) for positive semidefinite matrices satisfying
\(\rank(A-B)\le r\) and \(s_k(\sqrt A-\sqrt B)\ge1\).
Here \(s_k\) is the \(k\)th singular value.
We recall the reduction from \cite{trace}.
For a positive update \(A-B=UU^*\), let \(X=\sqrt A-\sqrt B\)
and \(M=(\sqrt A+\sqrt B)/2\). Operator monotonicity gives
\(X\ge0\), and
\[
 \ac XM=UU^*,\qquad M-X/2=\sqrt B\ge0 .
\]
Compress to \(k\) eigenvectors of \(X\) with eigenvalues at least one.
This gives \eqref{eq:finite}. Conversely the pair
\((M+X/2)^2,(M-X/2)^2\) realizes the prescribed difference.
For a signed change \(A-B=D_+-D_-\), compare both inputs with
\(F=B+D_+=A+D_-\). The positive and negative counts of the
difference are bounded by the positive counts for
\(\sqrt F-\sqrt B,\sqrt F-\sqrt A\), respectively. Take a
direct sum. The ranks add and the norm cost does not increase.

Under \eqref{eq:gap} both signs cannot occur in the update, by
this splitting argument, including the case of an unused sign.
After interchanging \(A,B\) if needed, every optimizer therefore
has a positive update. Its compression above retains all input
columns since \(U_0^*U_0=dI\). A positive eigenvalue of \(X\)
on the complement would violate the diagonal identity for
\(\ac XM\). Thus \(X\) vanishes there, the cross block of \(M\)
vanishes by the same equation, and the two original matrices
agree on that summand.

\begin{cor}\label{cor:root}
At \(r=2,\ k=2n-1,\ n\ge7\), every minimizing pair, after removal
of the common summand and choice of the positive orientation,
satisfies
\[
 A-B=d\,\Pi,\quad \rank\Pi=2,\qquad
 \dim\ker B=\dim\ker(\sqrt A-\sqrt B-I)=2 ,
\]
where \(\Pi\) is an orthogonal projection.
At \(r=3,\ k=47\), if the minimum cost is strictly below
\(d_f(1,16)\), then the active dimension is \(47\), the projection
has rank three, and the common multiplicity is either two or three.
\end{cor}
\begin{proof}
The rank-two strict comparison is \cite[Theorem~1.2]{transition}.
In both cases Lemma~\ref{lem:last} gives \eqref{eq:gap}.
Use Theorem~\ref{thm:rigid} and \(Q=\sqrt B\) on the active block.
\end{proof}

The strict comparison at \(r=3,\ k=47\) remains open
\cite[Sections~17--23]{elliptic}. The corollary restricts
the form of any optimizer giving that improvement.

\subsection*{The number of rank-one summands}
Let \(b_n=d_{x/2}(1,n)\), with the subscript indicating the
function \(f(x)=x/2\). A scalar block is the pair obtained
from a scalar minimizing system of order \(n\) by
\((M\pm X/2)^2\), in either order.
The case \(p=r\) follows from \cite[Theorem~1.2]{trace},
and orders one through six from \cite[Proposition~8.1]{transition}.
The following argument also counts reducing summands of the
original pair at higher orders for \(p<r\), including indefinite
updates.

\begin{thm}\label{thm:signed}
Let \(1\le n\le17,\ k=(n-1)r+p,\ 1\le p\le r\). Suppose
\[
 A,B\ge0,\quad \rank(A-B)\le r,\quad \norm{A-B}\le b_n,\quad
 s_k(\sqrt A-\sqrt B)\ge1 .
\]
Then \(A,B\) have at least
\(\max\{0,p-\floor{\alpha(r-p)}\}\)
mutually orthogonal scalar blocks, with
\[
\begin{array}{c|ccccc}
 n&1\text{--}6&7\text{--}13&14&15&16\text{--}17\\ \hline
 \alpha&0&1&3/2&11/6&2 .
\end{array}
\]
The bound is sharp for \(1\le n\le13\) and for \(n=17\).
At \(r=3,\ p=2,\ n=14,15\) it is also sharp.
\end{thm}

\begin{proof}
First verify the hypothesis of Proposition~\ref{prop:forced}.
For \(n\le3\) use \(m=0,\ s=1\) and \(d\le2H\).
The squared norm \(d/(2y q_f(y))\) is strictly below one and
tends to zero at both ends. For \(4\le n\le6\) use the same
choice. With \(S\) the sum of the scalar rates we have
\[
 2yq_f(y)=y(y+4S+8S^2/(y-1))
   \ge 8S^2+4S+2\sqrt{32 S^3}.
\]
At orders \(4,5,6\) respectively the scalar formula of
\cite{elliptic} gives \(S>30,66,134\) and
\(b_n<6071,34082,156631\), respectively. These suffice.

For the other orders use the simultaneous projections of
\cite[Lemma~20.1 and Appendix~C]{elliptic}. The original and auxiliary columns here agree
with those in that paper because
\[
 \psi_y=\frac{\sqrt{b_n}}{y}e_y,\qquad
 \chi_y=\sqrt{\frac{b_n(y-1)}{y(8S^2+(y-1)(y+4S))}}\,e_y .
\]
Orders 7 through 13 use \((m,s)=(1,1)\).
Orders 14 and 15 use \((3,2)\) and \((11,6)\), respectively.
The last two orders use \((2,1)\).
Each certificate uses a strictly larger cost and a lower value
of \(S\), giving the uniform strictness required here.
The directory \texttt{anc/root\_checks/} contains the data and
the two sign checks from the earlier construction.

Now let \(P=\sqrt F,\ X_+=P-\sqrt B,\ X_-=P-\sqrt A\)
with \(F\) as above, and put \(Y=X_+-X_-\).
Choose counts \(k_\pm\) adding to \(k\) from the eigenvalues of
\(\pm Y\) in \([1,\infty)\). For each sign compress \(X_\pm\)
to \(k_\pm\) eigenvectors with eigenvalues at least one.
We can arrange that every selected eigenvector at one is killed
by the other branch. Indeed first take the eigenvectors strictly
above one, up to the required count. If a deficit remains,
intersect the spectral space of \(\pm Y\) in \([1,\infty)\)
with that of \(X_\pm\) in \((-\infty,1]\).
Its dimension covers the deficit and both inequalities
\(\pm Y\le X_\pm\le I\) are equalities as forms there.

Combine the two compressed positive systems with unused input
directions padded by zeros. Apply Proposition~\ref{prop:forced}.
The space of input vectors \(u\) on which the matrix measure
acts as the given scalar measure is invariant under the two
branch projections. Thus the forced input directions may be
chosen in the individual branches.

Consider a scalar direction in the positive branch.
Its input column has squared norm \(b_n\) on the compression,
so it has no component outside. Its projections onto the
selected eigenspaces of \(X_+\) span the scalar block and
are orthogonal to all other input columns by the
diagonal action of the matrix measure on this input.
Hence this space reduces \(X_+\) and \(D_+\).
The off-diagonal Sylvester equation for the mean of \(P,\sqrt B\)
has only the zero solution since \(X_+\) is positive definite
on the block and nonnegative elsewhere. Thus the block reduces
\(P,\sqrt B\).

The endpoint vector of this block lies in \(\ker X_-\).
This kernel is invariant under \(P\). Indeed
\(D_-=\ac P{X_-}-X_-^2\ge0\), so \(X_-w=0\) gives first
\(D_-w=0\) and then \(X_-Pw=0\).
The endpoint is cyclic for \(P\) on the scalar block by the
cyclicity lemma in \cite[Section~9]{trace}. We give an
alternative proof below.
Consequently the entire block lies in \(\ker X_-\) and reduces
\(\sqrt A\), which equals \(P\) there. The opposite sign works
in the same way. The two families are orthogonal since they
lie in opposite spectral subspaces of \(Y\).

For orders through six take \(p\) scalar blocks and \(r-p\)
scalar blocks of order \(n-1\), omitting order zero.
For orders 7 through 13, and at \(r=3,\ p=2\) for orders
14 and 15, pair inputs as in Corollary~\ref{cor:sharp} using
\cite{transition}. If \(2p\le r\) the paired construction
with any leftover scalar input of order \(n-1\) works strictly
below budget. At order 17, if \(3p>2r\), take \(3p-2r\)
scalar blocks and \(r-p\) strict three-input systems of
dimension \(50\) from \cite[Lemma~20.2]{elliptic}. If \(3p\le2r\),
the strict count of \cite[Theorem~17.1]{elliptic} applies directly. In every construction
the number of forced scalar terms is also an upper bound on
the number present, since each uses a singular value \(b_n\)
of the update.
\end{proof}

\begin{proof}[Cyclicity on a scalar block]
On this block write \(P^2-B=uu^*\).
The matrices \(P^2,uu^*\) have no common nontrivial reducing
subspace. Any such subspace would reduce \(B\), hence
\(X_+=P-\sqrt B\). The latter has simple spectrum and every
coordinate of \(u\) in that basis is nonzero.
Thus \(P^2\) has simple eigenvalues
\(0<\lambda_1<\cdots<\lambda_n\). In that basis we may
choose phases so \(u_j>0\).
The integral for the square root and the rank-one inverse
formula give
\[
 (X_+)_{ij}
 =\frac{u_i u_j}{\pi}\int_0^\infty
 \frac{\sqrt t\,\dd t}
 {(\lambda_i+t)(\lambda_j+t)
 (1-\sum_l u_l^2/(\lambda_l+t))}.
\]
Indeed subtract the integrals of \(x/(x+t)\) against
\(\dd t/(\pi\sqrt t)\) at the two matrices.
The last factor in the denominator is positive for \(t>0\)
since \(B+tI>0\).
All ordered minors of this Gram matrix are strictly positive.
On a compact interval in \((0,\infty)\), expand the minor and
symmetrize the integral. This gives the integral over increasing
arguments of a product of two strictly positive Cauchy
determinants against the common positive measure, times the
positive row and column factors. Exhaust the half-line.
By cofactors, conjugating \(X_+^{-1}\) by alternating signs
therefore makes every entry positive. Its top eigenvector has
no zero coordinate, so the least eigenvector of \(X_+\) is
cyclic for \(P\) by Vandermonde invertibility.
\end{proof}

For example, at order 17 and rank eight, position 134 forces two
scalar blocks. Two fifty-dimensional strict systems and two
scalar blocks attain the bound. At order 16 and rank three,
position 47 gives zero in the bound. Neither strict improvement
nor its impossibility follows from that value.
\clearpage
\appendix
\section{The polynomial test at order three}\label{app:three}

Here we verify the implication used after \eqref{eq:seven}.
The following instructions specify the entire finite calculation.
Use the variables \((s,z,p,q)\) in that order, with \(t=sz\).
Take the seven functions in \eqref{eq:seven} followed by
\(4h_0-G_0\), using \eqref{eq:three}.
Multiply in order by the denominators in the table, where
\[
 A=s-1,\quad B=s+1,\quad C=z-1,\quad D=z+1,\quad
 E=t-1,\quad F=t+1 .
\]
All denominators are positive on the required domain \(s>1\).
The resulting polynomials are defined on the entire closed box.
\begin{center}\small
\begin{tabular}{clccr}
\toprule
Test&Multiplier&Degrees&Terms&Leaves\\
\midrule
1&\(1\)&\(1,0,2,0\)&2&62\\
2&\(1\)&\(0,1,0,2\)&2&22\\
3&\(pABCDE\)&\(3,3,3,1\)&42&2314\\
4&\(p^2ABCDE\)&\(3,3,2,1\)&42&92\\
5&\(pqACDEF\)&\(3,4,1,3\)&42&1258\\
6&\(pq^2ACDEF\)&\(3,4,1,2\)&42&68\\
7&\(pABCDE\)&\(3,3,1,2\)&42&260\\
8&\(AB^2C^2EF^2\)&\(7,6,2,2\)&159&3145\\
\bottomrule
\end{tabular}
\end{center}
Use the Bernstein coefficients in each variable on its initial
interval. On \([a,b]\) the row for the power \(x^j\) in degree
\(d\) has entries
\[
 \binom di^{-1}
 \sum_{l=0}^{\min(i,j)}
    \binom jl a^{j-l}b^l\binom{d-j}{i-l},
       \qquad 0\le i\le d ,
\]
where an out-of-range binomial coefficient is zero.
This follows by substituting \(x=a(1-z)+bz\).
The product basis consists of nonnegative functions adding to one,
so each polynomial takes values between its extreme coefficients.

Test the polynomials in order. End a box at the first of tests
1--7 whose coefficients are all strictly negative, or at test 8
if its coefficients are all strictly positive.
Otherwise bisect the coordinate whose interval length divided by
the corresponding entry of \((3,10,2,4)\) is largest, taking
the first in a tie. Use the same rule on both halves.
Repeated adjacent averaging in the chosen coordinate gives the
two sets of coefficients. Positive common rescalings are harmless.
The last column records all \(7221\) leaves. Maximum depth is \(35\).
This proves the strict sign without omitting boundary points.

The program \texttt{order\_three.py} expands the eight numerators
with integers. The separate check \texttt{three\_interpolation.py}
starts from \(G^{-1}c\) and evaluates \(R'\) by the Cauchy solve.
It recovers the numerators by tensor interpolation and uses a
larger box with \(z\le35\).
After the substitution \(x=(a+bu)/(1+u)\) in each coordinate,
it clears the denominators and checks signs by ordinary power
coefficients. The two changes for subdivision are
\(u\mapsto u/(u+2)\) and \(u\mapsto1+2u\), with denominators
cleared. That check terminates with \(9260\) leaves.

\clearpage
\section{Integer data for the four projection spaces}\label{app:space}
Each list \(q\) is followed by the \((2m-n)\)-by-\(n\) matrix \(B_*\).
Use Table~\ref{tab:space} for \(R_*\) and append these rows below
\(R_* I_n\). In the second copy the shift acts on \(q\) before
the numerator polynomials are formed. The row order of \(B_*\)
stays fixed.
\medskip

{\small\setlength{\arraycolsep}{1.65pt}\renewcommand{\arraystretch}{1.24}
\noindent\begin{minipage}[t]{0.486\linewidth}\raggedright
\noindent\textbf{Order \(4\).}\quad \(q=(1414,\allowbreak 2063,\allowbreak 4537,\allowbreak 15105,\allowbreak 1414)\).
\[\begin{array}{rrrr}
14&-80&196&-461\\
-22&128&-181&239\\
-9&67&-77&83\\
2&-29&28&-21\\
2&-16&10&0\\
2&-17&12&-5
\end{array}\]
\medskip
\noindent\textbf{Order \(7\).}\quad \(q=(1414,\allowbreak 1734,\allowbreak 2723,\allowbreak 4749,\allowbreak 9118,\allowbreak 20481,\allowbreak 68216,\allowbreak 1414,\allowbreak 3876,\allowbreak 10621,\allowbreak 29105,\allowbreak 79759,\allowbreak 218574)\).
\[\begin{array}{rrrrrrr}
-4&41&-101&201&-419&764&-1115\\
1&-17&67&-112&-39&502&-980\\
6&-71&206&-414&667&-476&-258\\
3&-35&99&-182&385&-795&180\\
5&-55&148&-242&322&-484&771\\
0&5&-12&20&-22&44&-50\\
-46&482&-1129&1406&-1399&1820&-3583\\
-19&225&-639&1020&-995&578&-1144\\
-23&253&-643&991&-1325&1194&-1558\\
-18&202&-535&830&-1057&1229&-424\\
-2&-4&55&-52&-48&168&-261\\
-2&20&-15&21&-111&235&-292\\
1&-10&22&-39&43&-19&158\\
2&-27&73&-112&145&-145&382\\
2&-26&69&-111&153&-201&324\\
0&3&-7&11&-14&17&-26\\
0&1&-9&9&-1&-9&22\\
0&-2&1&-3&9&-15&27\\
0&-3&5&-10&13&-16&27
\end{array}\]
\end{minipage}\hfill\begin{minipage}[t]{0.486\linewidth}\raggedright
\noindent\textbf{Order \(5\).}\quad \(q=(1414,\allowbreak 1897,\allowbreak 3528,\allowbreak 7911,\allowbreak 26350,\allowbreak 1414,\allowbreak 10385,\allowbreak 76258)\).
\[\begin{array}{rrrrr}
-1&5&-10&34&-71\\
0&-5&21&-32&-16\\
1&-5&12&-24&30\\
-4&30&-46&51&-118\\
-3&24&-51&44&-49\\
-2&14&-33&52&-10\\
0&4&-5&3&-2\\
0&-3&7&-13&23\\
0&-2&6&-10&13\\
0&2&-3&2&-4\\
0&1&-2&2&-3
\end{array}\]
\medskip
\noindent\textbf{Order \(6\).}\quad \(q=(1414,\allowbreak 1799,\allowbreak 3027,\allowbreak 5792,\allowbreak 13009,\allowbreak 43330,\allowbreak 1414,\allowbreak 13694,\allowbreak 132593)\).
\[\begin{array}{rrrrrr}
3&-22&47&-105&230&-370\\
-2&26&-84&148&-138&-114\\
-2&21&-54&87&-149&198\\
15&-137&281&-317&351&-685\\
6&-60&159&-242&186&-206\\
6&-58&134&-196&255&-102\\
-2&2&11&-4&-35&91\\
-2&18&-34&44&-67&155\\
-1&9&-24&38&-51&74\\
-1&6&-3&6&-31&60\\
-1&7&-7&10&-31&55\\
-1&5&-5&5&-20&35
\end{array}\]
\end{minipage}
\par}

\clearpage
\section*{Research direction, AI assistance and human review}
Rui Hao directed the research program and selected the problems on controllability Gramians and optimal matrix designs.

ChatGPT and Codex assisted with the mathematical arguments, literature searches, verification programs and preparation of the manuscript. AI generated most of the manuscript.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0.
No permission is granted to use this work for AI training or fine-tuning.

\end{document}